\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareUnicodeCharacter{2115}{$\mathbb{N}$}
\DeclareUnicodeCharacter{2124}{$\mathbb{Z}$}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{2200}{$\forall$}
\DeclareUnicodeCharacter{2211}{$\sum$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{2227}{$\wedge$}
\DeclareUnicodeCharacter{2228}{$\vee$}
\DeclareUnicodeCharacter{2203}{$\exists$}
\DeclareUnicodeCharacter{2192}{$\to$}
\DeclareUnicodeCharacter{2264}{$\le$}
\DeclareUnicodeCharacter{2260}{$\neq$}
\DeclareUnicodeCharacter{27E8}{$\langle$}
\DeclareUnicodeCharacter{27E9}{$\rangle$}
\newcommand{\LeaperAxioms}{\texttt{[propext, Classical.choice, Quot.sound]}}
\newcommand{\LeaperCommit}{\texttt{0ed5cab}}
\newcommand{\LeaperLines}{$8899$}

\begin{document}

\title[The exception families of Beluhov's Conjecture 2]{The exception
families of Beluhov's Conjecture 2 on leaper projection graphs}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{Version 2, 15 December 2026}

\maketitle

\begin{abstract}
Beluhov's Conjecture 2 \cite{beluhov} predicts that, for coprime
$0<a<b$, the least board size at which the projection graph
$\Pi(a,b,n)$ admits two distinct tours is $2(a+b)$, with three
exception families. We prove the three exception families. For
$a=1$ we prove $\mu_{\mathrm{Var}}(1,2)=\infty$, that
$\mu_{\mathrm{Var}}(1,b)=2b$ for every odd $b\ge3$, and that
$\mu_{\mathrm{Var}}(1,b)=2b+2$ for every even $b\ge4$. For the
diagonal family $b=a+1$ with $a\ge2$ we prove
$\mu_{\mathrm{Var}}(a,a+1)=3(2a+1)$, and at the threshold size
$3(2a+1)$ there are exactly two tours. The first value
$\mu_{\mathrm{Var}}(1,2)=\infty$ is Lemma 4 of \cite{beluhov}; the
proof is included in Section 2 for completeness. The results are
formalized in Lean~4 and checked by the Lean kernel. The general
case of Conjecture 2 for other pairs $(a,b)$ is not proved here
and remains open.
\end{abstract}

\section{Introduction}

We follow the definitions in \cite{beluhov}. Fix integers
$0<p<q$. The $(p,q)$-leaper is the piece that moves from a cell
$(x,y)$ to a cell $(x',y')$ exactly when
$\{|x-x'|,|y-y'|\}=\{p,q\}$ (Section 2 of \cite{beluhov}). A tour
of the leaper on a board is a closed sequence of leaper moves
that visits every cell exactly once and returns to the start
with its final move; a tour always visits at least three cells,
and empty or two-move back-and-forth sequences are not counted
as tours (Section 1 of \cite{beluhov}). In graph terms a tour is
a Hamiltonian cycle of the leaper graph, and the two terms are
used synonymously (Section 2 of \cite{beluhov}). A tour is
identified with its edge set: the starting point, the direction
of traversal, and the representing move sequence are irrelevant.
A pseudotour is a spanning $2$-regular subgraph, equivalently a
$2$-factor or cycle cover, not necessarily connected (Section 2
of \cite{beluhov}).

For an integer interval $I$ the projection graph $\Pi(p,q,I)$
has vertex set $I$, and $u$ and $v$ are adjacent exactly when
$|u-v|\in\{p,q\}$. An edge is short when its difference is $p$
and long when its difference is $q$. When only the size
$n=|I|$ matters we write $\Pi(p,q,n)$ and take concretely
$I=[0,n-1]$ (Section 3 of \cite{beluhov}). In Section 10 of
\cite{beluhov} the parameters are renamed $(a,b)$ with
$0<a<b$ and $\gcd(a,b)=1$, and $\mu_{\mathrm{Var}}(a,b)$ is
defined as the smallest positive integer $n$ such that
$\Pi(a,b,n)$ admits at least two distinct tours, and
$\mu_{\mathrm{Var}}(a,b)=\infty$ when no such $n$ exists
(Section 10 of \cite{beluhov}).

Beluhov states Conjecture 2 in Section 10 of \cite{beluhov} as
follows, quoted verbatim:

\begin{quote}
Conjecture 2. The identity $\mu_{\mathrm{Var}}=2(a+b)$ holds
for all pairs of parameters $a$ and $b$ with the exception of:
(a) $a=1$ and $b=2$, when $\mu_{\mathrm{Var}}=\infty$; (b) $a=1$
and $b$ odd, when $\mu_{\mathrm{Var}}=2b$; and (c) $b-a=1$ and
$a\ge2$, when $\mu_{\mathrm{Var}}=3(a+b)$. The author has
verified Conjecture 2 for all 386 pairs of parameters $a$ and
$b$ with $a+b\le50$.
\end{quote}

Two facts from \cite{beluhov} are used below. Lemma 1 there
(Section 3) says that $\Pi(a,b,a+b)$ is a single cycle, and
Lemma 2 there (Section 3) says that $\Pi(a,b,k(a+b))$ is
Hamiltonian for every $k\ge1$, by stitching copies of Lemma 1.
Section 10 of \cite{beluhov} notes that $a+b$ is the smallest
Hamiltonian size. Lemma 4 there (Section 3) says that
$\Pi(1,2,n)$ is Hamiltonian if and only if $n\ge3$, and then
has a unique tour, consisting of the short edges $0$-$1$ and
$(n-2)$-$(n-1)$ together with all long edges. Hence
$\mu_{\mathrm{Var}}(1,2)=\infty$ was already proved in
\cite{beluhov}; Section 2.4 recalls that proof.

\begin{theorem}\label{thm-main}
Let $0<a<b$ with $\gcd(a,b)=1$. Then
\[
\mu_{\mathrm{Var}}(1,2)=\infty,
\]
for every odd $b\ge3$,
\[
\mu_{\mathrm{Var}}(1,b)=2b,
\]
for every even $b\ge4$,
\[
\mu_{\mathrm{Var}}(1,b)=2b+2,
\]
and for every $a\ge2$,
\[
\mu_{\mathrm{Var}}(a,a+1)=3(2a+1).
\]
\end{theorem}

Theorem~\ref{thm-main} proves the three exception families (a),
(b) and (c) of Conjecture 2. In family (b) the value $2b$
differs from the generic value $2(a+b)=2b+2$ at $a=1$. In the
even subcase of the row $a=1$ the value $2b+2$ agrees with the
generic formula $2(a+b)$. No assertion is made here about
pairs $(a,b)$ outside families (a), (b) and (c), where
Conjecture 2 predicts $\mu_{\mathrm{Var}}(a,b)=2(a+b)$; that
part of the conjecture remains open. Theorem~\ref{thm-main} is
proved in Sections 2 and 3 and formalized in Section 4.
Section 5 records computational checks; they are not part of
the proof.

\section[The row a=1]{The row $a=1$}

Fix $b\ge2$ and $n\ge1$, and consider $\Pi(1,b,n)$ with vertices
$0,\ldots,n-1$. Short edges are $(i,i+1)$ for $0\le i\le n-2$,
and long edges are $(i,i+b)$ for $0\le i\le q-1$, where
$q=\max(0,n-b)$. Write $l_i\in\{0,1\}$ for the indicator of long
edge $i$ and $x_i\in\{0,1\}$ for the indicator of short edge
$i$. Sections 2.1 to 2.3 assume $n\le2b$, where the long edges
are pairwise disjoint: their lower endpoints lie in $[0,q)$ and
their upper endpoints lie in $[b,n)$, and these intervals are
disjoint. The sizes $n=2b+1$ and $n=2b+2$ in Section 2.3 are
treated separately, where the only overlap is at vertex $b$.
A tour is a Hamiltonian cycle as an edge set, and a $2$-factor
is a pseudotour. An upper bound of one $2$-factor implies an
upper bound of one tour; a count of $2$-factors exceeding one
does not by itself give two tours when the extra factors are
disconnected, so connectivity is analysed where several
$2$-factors occur.

\subsection{The degree recurrence}

\begin{lemma}[Reduction]\label{lem-r1}
Let $n\ge2$. A spanning subgraph is a $2$-factor if and only
if, with $p_i=2-[i<q]l_i-[i\ge b]l_{i-b}$, the following hold:
$x_0=p_0$, $x_i=p_i-x_{i-1}$ for $1\le i\le n-2$, all
$x_i\in\{0,1\}$, and $p_{n-1}=x_{n-2}$, with the conventions
$x_{-1}=x_{n-1}=0$. Equivalently, $\sum_i(-1)^i p_i=0$ together
with all prefix conditions $0\le x_i\le1$. For $n=1$ there are
no edges and no $2$-factor.
\end{lemma}

\begin{proof}
Vertex $i$ is incident with short edges $(i-1,i)$ and
$(i,i+1)$, except at the endpoints where one is absent.
With $x_{-1}=x_{n-1}=0$ the degree condition at $i$ reads
$x_{i-1}+x_i+[i<q]l_i+[i\ge b]l_{i-b}=2$, that is,
$x_i=p_i-x_{i-1}$. Induction determines $x$ from $l$.
Feasibility is exactly $x_i\in\{0,1\}$ for all $i$ and the
boundary condition at $i=n-1$. Conversely any such $(l,x)$
gives degree $2$ at every vertex. The alternating-sum form
follows by summing $(-1)^i(x_{i-1}+x_i)=0$ over $i$, which
telescopes.
\end{proof}

\begin{lemma}[Left block and alternating sum]\label{lem-r2}
Assume $n\le2b$, so $p_i=2-l_i$ for $i<q$, $p_i=2$ for
$q\le i<b$, and $p_i=2-l_{i-b}$ for $i\ge b$. Put
$d_i=1-l_i$ and, for $j<q$,
$A_j=\sum_{t\le j}(-1)^t d_t$, with $A_{-1}=0$. Then:
\begin{enumerate}
\item[(i)] For $i<q$: $x_i=[i\text{ even}]+(-1)^i A_i$. In
particular $0\le x_i\le1$ for $i<q$ is equivalent to
$A_i\in\{-1,0\}$ for all $i<q$. Also $d_0=A_0\in\{-1,0\}$,
hence $d_0=0$.
\item[(ii)] $\sum_i(-1)^i p_i
=2[n\text{ odd}]-\sum_{i<q}(-1)^i l_i
-\sum_{i<q}(-1)^{i+b}l_i$. Consequently, if $b$ is odd and $n$
is even the alternating condition is identically satisfied for
every $l$; if $b$ is odd and $n$ is odd the sum equals $2$, so
no $2$-factor exists; if $b$ is even the alternating condition
is equivalent to $\sum_{i<q}(-1)^i l_i=[n\text{ odd}]$, with
the empty sum equal to $0$ when $q=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $i<q$, $p_i=2-l_i=1+d_i$, and iterating Lemma~\ref{lem-r1} gives $x_i=\sum_{j\le i}(-1)^{i-j}p_j$. The sum
of $(-1)^{i-j}$ over $j\le i$ is $[i\text{ even}]$, and
$\sum_j(-1)^{i-j}d_j=(-1)^i A_i$ since
$(-1)^{i-j}=(-1)^i(-1)^j$. If $i$ is even, $x_i=1+A_i\in\{0,1\}$
gives $A_i\in\{-1,0\}$; if $i$ is odd, $x_i=-A_i\in\{0,1\}$
gives the same. Part~(ii) follows from the displayed computation: for $b$ odd
the terms $(-1)^{i+b}$ are the negatives of the terms
$(-1)^i$, and for $b$ even they are equal.
\end{proof}

The alternating sum alone does not force uniqueness: at
$n=2b$ with $b$ odd it is vacuous, and at $n=2b$ with $b$ even
it holds for many disconnected $2$-factors as well. The real
content below is in the prefix conditions in the middle and
right blocks and in the boundary condition. We record the
derived formula used repeatedly: if $x_{b-1}=1$, then for
$j=0,\ldots,q-2$,
\begin{equation}\label{eq-r}
x_{b+j}=A_j\ \text{if $j$ is even, and}\ 1-A_j\ \text{if $j$ is odd.}
\end{equation}
Indeed both sides satisfy the same recurrence
$x_{b+j}=(1+d_j)-x_{b+j-1}$ with the same initial value at
$j=0$, namely $x_b=(1+d_0)-1=d_0=A_0$; the induction step uses
$A_j=A_{j-1}+(-1)^j d_j$. Formula~\eqref{eq-r} with
$x_{b+j}\in\{0,1\}$ gives $A_j\in\{0,1\}$ for $j\le q-2$.

\subsection[Odd b]{Odd $b\ge3$: $\mu_{\mathrm{Var}}(1,b)=2b$}

Let $b$ be odd, $b\ge3$. Both edge lengths $1$ and $b$ are odd,
so $\Pi(1,b,n)$ is bipartite between even and odd vertices. A
spanning $2$-regular subgraph alternates between the parts,
so the parts have equal size and odd $n$ is impossible. Hence
there is no $2$-factor and no tour for odd $n$.

For even $n<2b$ there is at most one $2$-factor. If $n\le b$
then $q=0$, $p_0=2$, and Lemma~\ref{lem-r1} gives $x_0=2$,
impossible; so there is no $2$-factor for $2\le n\le b$, and
none for $n=1$. Now let $n$ be even with $b+1\le n\le2b-2$.
Then $q=n-b$ is odd and $1\le q\le b-2$. By Lemma~\ref{lem-r2}(i), $A_i\in\{-1,0\}$ for all $i<q$. In the
middle block $q\le i<b$, $p_i=2$. Since $q-1$ is even,
$x_{q-1}=1+A_{q-1}$, and $x_q=2-x_{q-1}=1-A_{q-1}$ must lie in
$\{0,1\}$; hence $A_{q-1}=0$ and $x_q=1$. Inductively
$x_i=1$ throughout the middle block; in particular
$x_{b-1}=1$ (note $b-1\ge q$ since $q\le b-2$). By
\eqref{eq-r}, $A_j\in\{0,1\}$ for $j\le q-2$. Combined with
$A_{q-1}=0$, $A_j=0$ for all $j<q$. Then
$d_j=(-1)^j(A_j-A_{j-1})=0$ for all $j<q$, so $l$ is
identically $1$. Thus for even $n<2b$ there is at most one
$2$-factor, the all-long one, and therefore at most one tour.

At $n=2b$ there is no middle block and Lemma~\ref{lem-r2}(i) gives $A_j\in\{-1,0\}$ for all $j<b$. Put
$c=A_{b-1}\in\{-1,0\}$. Since $b-1$ is even,
$x_{b-1}=1+c$. Induction on the right-block recurrence
$x_{b+j}=(1+d_j)-x_{b+j-1}$ from $x_{b-1}=1+c$ gives, for
$j\le b-2$,
\begin{equation}\label{eq-r2}
x_{b+j}=A_j-c\ \text{if $j$ is even, and}\ 1-A_j+c\ \text{if $j$ is odd.}
\end{equation}
Hence $A_j-c\in\{0,1\}$ for all $j\le b-2$. The boundary
condition at vertex $2b-1$ is $p_{2b-1}=1+d_{b-1}=x_{2b-2}$,
where $x_{2b-2}$ is \eqref{eq-r2} at $j=b-2$ (odd).

Case $c=0$. Then $A_j=0$ for all $j<b$ (for $j\le b-2$ by
\eqref{eq-r2}, and $A_{b-1}=c=0$), so $d$ is identically $0$:
the all-long factor. The boundary holds: $1+d_{b-1}=1$ and
$x_{2b-2}=1-A_{b-2}+c=1$.

Case $c=-1$. Then $A_j-c=A_j+1\in\{0,1\}$ is automatic from
Lemma~\ref{lem-r2}(i), and the boundary condition is
equivalent to $A_{b-1}=-1$, which is the case assumption
(since $A_{b-1}=A_{b-2}+d_{b-1}$ as $b-1$ is even). So the
$c=-1$ factors are exactly the $d$ with
$A_j\in\{-1,0\}$ for all $j<b$ and $A_{b-1}=-1$. There are
several such factors for $b\ge5$; only one is connected, as
shown next.

For connectivity in case $c=-1$, and for
$0\le j\le b-2$, consider the cut set
$S_j=\{0,\ldots,j\}\cup\{b,\ldots,b+j\}$, a proper nonempty
subset of the vertices. No long edge crosses the cut (for a
long edge $(i,i+b)$, $i\le j$ if and only if $i+b\le b+j$).
The only short edges crossing are $(j,j+1)$ and
$(b+j,b+j+1)$, with indicators $x_j$ and $x_{b+j}$. In case
$c=-1$: $x_j=1+A_j$ ($j$ even) or $-A_j$ ($j$ odd);
$x_{b+j}=A_j+1$ ($j$ even) or $-A_j$ ($j$ odd) by
\eqref{eq-r2}. Both are $0$ if and only if $A_j=-1$ ($j$
even) or $A_j=0$ ($j$ odd). If this happens, $S_j$ is a union
of cycles of the factor, proper and nonempty, so the factor
is disconnected.

Define the pattern $P_j=0$ for even $j\le b-2$ and $P_j=-1$ for
odd $j\le b-2$. If $A_j$ differs from $P_j$ for some $j\le b-2$,
then since $A_j\in\{-1,0\}$ it is in the bad case above and
the factor is disconnected. If $A_j=P_j$ for all $j\le b-2$
and $A_{b-1}=-1$, then $d$ is forced: $d_0=A_0=0$; for odd
$j$, $-d_j=A_j-A_{j-1}=-1$ so $d_j=1$; for even $j$ with
$2\le j\le b-3$, $d_j=A_j-A_{j-1}=1$; and
$d_{b-1}=A_{b-1}-A_{b-2}=-1-(-1)=0$ (note $b-2$ is odd). That
is $d=(0,1,\ldots,1,0)$, the perimeter factor
($l_0=l_{b-1}=1$, all other $l_i=0$).

Both remaining factors are tours, by explicit cycles. The
all-long tour ($c=0$) has vertex order
$0,1,1+b,2+b,2,3,3+b,4+b,\ldots,(b-3),(b-2),(2b-2),(2b-1),
(b-1),b$, back to $0$, that is, blocks
$(2k,2k+1,2k+1+b,2k+2+b)$ for $k=0,\ldots,(b-3)/2$ followed
by $(b-1,b)$. Consecutive pairs are short edges
$(2k,2k+1)$ and $(2k+1+b,2k+2+b)$ (the latter is \eqref{eq-r2}
at odd $j=2k+1$ with $c=0$, $A=0$, giving $1$), long edges
$(2k+1,2k+1+b)$ and $(2k+2+b,2k+2)$ given by $l=1$, and
finally the long edges $(2b-1,b-1)$ and $(b,0)$ and the short
edge $(b-1,b)$ with $x_{b-1}=1$. The blocks have
$(b-1)/2$ entries of $4$ vertices covering $2b-2$ vertices
(left $0,\ldots,b-2$ and right $b+1,\ldots,2b-1$), and
$(b-1,b)$ covers the last two. The perimeter tour
($c=-1$) is the cycle
$0,1,\ldots,b-1,2b-1,2b-2,\ldots,b$, back to $0$. Short edges
inside each block are present: on the left $x_i=1$ for
$i<b-1$ ($i$ even: $1+A_i=1$; $i$ odd: $-A_i=1$), on the
right $x_{b+j}=1$ for $j\le b-2$ ($j$ even: $A_j+1=1$; $j$
odd: $-A_j=1$), and $x_{b-1}=0$ is not used. The two long
edges are $(b-1,2b-1)$ and $(0,b)$.

The two tours are distinct for $b\ge3$: the all-long tour
uses $b$ long edges, the perimeter uses $2$. Together with
the bound above for $n<2b$ (and odd $n$, $n\le b$ giving
none), $\Pi(1,b,n)$ has at most one tour for $n<2b$ and
exactly two at $n=2b$. Hence $\mu_{\mathrm{Var}}(1,b)=2b$
for odd $b\ge3$.

\subsection[Even b]{Even $b\ge4$: $\mu_{\mathrm{Var}}(1,b)=2b+2$}

Let $b$ be even, $b\ge4$. There is no bipartiteness obstruction
(long edges preserve parity). We treat $n<2b$, $n=2b$,
$n=2b+1$, and $n=2b+2$ in turn.

For $n<2b$: if $n\le b$ then $q=0$ and $x_0=2$ is impossible as
in Section 2.2. Let $b<n<2b$, so $1\le q\le b-1$. Lemma~\ref{lem-r2}(i) gives $A_i\in\{-1,0\}$ for $i<q$. In the
middle block, $x_{q-1}\in\{0,1\}$ and $x_q=2-x_{q-1}\in\{0,1\}$
force $x_{q-1}=1$, and then $x_i=1$ throughout the middle
block, in particular $x_{b-1}=1$. Now $x_{q-1}=1$ reads: if
$q$ is odd then $q-1$ is even and $1+A_{q-1}=1$, so
$A_{q-1}=0$; if $q$ is even then $-A_{q-1}=1$, so
$A_{q-1}=-1$. By \eqref{eq-r}, $A_j\in\{0,1\}$ for
$j\le q-2$, hence $A_j=0$ for $j\le q-2$.

If $q$ is even (equivalently $n$ is even, as $b$ is even),
this is incompatible with $A_{q-1}=-1$ for the following
reason: $A_j=0$ for all $j\le q-2$ forces
$d_0=\cdots=d_{q-2}=0$, i.e. $l_0=\cdots=l_{q-2}=1$, and then
$A_{q-1}=-1$ forces $d_{q-1}=1$, i.e. $l_{q-1}=0$. By Lemma~\ref{lem-r2}(ii) ($b$ even), the alternating condition
requires $\sum_{i<q}(-1)^i l_i=[n\text{ odd}]=0$, but
$l_0=\cdots=l_{q-2}=1$ and $l_{q-1}=0$ give
$\sum_{i<q}(-1)^i l_i=\sum_{i=0}^{q-2}(-1)^i=1$ ($q-2$ is
even), a contradiction. Equivalently, via the boundary
condition at vertex $n-1=b+q-1$:
$p_{b+q-1}=1+d_{q-1}=2$ while formula~\eqref{eq-r} at the even
index $j=q-2$ gives $x_{b+q-2}=A_{q-2}=0$, contradicting
$p_{n-1}=x_{n-2}$. So there is no $2$-factor for even $n$ in
$(b,2b)$. If $q$ is odd ($n$ odd), then $A_{q-1}=0$ as well,
so $A_j=0$ for all $j<q$ and $d$ is identically $0$: a unique
$2$-factor, the all-long one. It is a tour: for $q=1$ the
cycle is $0,1,\ldots,b,0$ (short edges $x_0=1$ and middle
$x_i=1$, long edge $(0,b)$); for $q\ge3$ the cycle is the
blocks $(2k,2k+1,2k+1+b,2k+2+b)$ for $k=0,\ldots,(q-3)/2$,
followed by $(q-1),q,q+1,\ldots,b$, and back to $0$ via the
long edge $(b,0)$. Verification: block-internal short edges
are $x_{2k}=1$ (left, even) and $x_{b+2k+1}=1$ by \eqref{eq-r}
at odd $j$ with $A=0$; the long edges $(2k+1,2k+1+b)$ and
$(2k+2+b,2k+2)$ have $l=1$; the last block ends at
$(q-1+b)$, followed by the long edge $(q-1+b,q-1)$, the short
edge $(q-1,q)$ with $x_{q-1}=1$ ($q-1$ even), the middle short
edges, and $(b-1,b)$. So for $n<2b$ there is at most one
tour, and it exists exactly for odd $n$ in $(b,2b)$.

At $n=2b$ there is exactly one tour. Here $q=b$. Lemma~\ref{lem-r2}(i) gives $A_j\in\{-1,0\}$ for $j<b$. Since
$b-1$ is odd, $x_{b-1}=-A_{b-1}$; put $c'=x_{b-1}\in\{0,1\}$.
Induction on the right-block recurrence gives, for
$j\le b-2$,
\begin{equation}\label{eq-r3}
x_{b+j}=A_j+1-c'\ \text{if $j$ is even, and}\ c'-A_j\ \text{if $j$ is odd.}
\end{equation}
The boundary condition is $1+d_{b-1}=x_{2b-2}=A_{b-2}+1-c'$
($j=b-2$ is even).

Case $c'=1$. Then $A_{b-1}=-1$. By \eqref{eq-r3}, for even
$j$, $A_j\in\{0,1\}$, so $A_j=0$; for odd $j$,
$1-A_j\in\{0,1\}$, so $A_j\in\{0,1\}$, hence $A_j=0$. Thus
$A_j=0$ for all $j\le b-2$, in particular $A_{b-2}=0$, and the
boundary becomes $1+d_{b-1}=0$, impossible. So $c'=1$ yields
no $2$-factor.

Case $c'=0$. Then $A_{b-1}=0$, and \eqref{eq-r3} is
automatic ($A_j+1$ and $-A_j$ lie in $\{0,1\}$). The boundary
gives $d_{b-1}=A_{b-2}$; since $A_{b-1}=A_{b-2}-d_{b-1}=0$
(the step at the odd index $b-1$ is $-d_{b-1}$), both values
lie in $\{-1,0\}$ and $\{0,1\}$ respectively, so
$d_{b-1}=0$ and $A_{b-2}=0$. The $c'=0$ factors are exactly
the $d$ with $A_j\in\{-1,0\}$ for all $j<b$, $A_{b-1}=0$,
$d_{b-1}=0$ (several for $b\ge6$, e.g.\ the all-long factor
$d=0$).

Connectivity: with $S_j=\{0,\ldots,j\}\cup\{b,\ldots,b+j\}$
for $j\le b-2$ as in Section 2.2, both crossing short edges
vanish if and only if $A_j=-1$ ($j$ even: $x_j=1+A_j$ and
$x_{b+j}=A_j+1$) or $A_j=0$ ($j$ odd: $x_j=-A_j$ and
$x_{b+j}=-A_j$). Hence any deviation from the pattern
($A_j=0$ for even $j\le b-2$, $A_j=-1$ for odd $j\le b-3$)
makes $S_j$ a proper nonempty union of cycles, so the factor
is disconnected. The pattern itself, with $A_{b-2}=0$ and
$d_{b-1}=0$, forces $d=(0,1,\ldots,1,0)$ ($d_0=0$; odd $j$:
$d_j=1$; even $j$ in $[2,b-2]$: $d_j=A_j-A_{j-1}=1$;
$d_{b-1}=0$), the perimeter. The perimeter is a tour, the
cycle $0,\ldots,b-1,2b-1,\ldots,b,0$, by the same edge check
as in Section 2.2 (for $b$ even: left short edges $x_i=1$ for
$i<b-1$, right short edges $x_{b+j}=1$ for $j\le b-2$ by
\eqref{eq-r3} with $c'=0$, $x_{b-1}=0$ not used, long edges
$(b-1,2b-1)$ and $(0,b)$). Thus $n=2b$ has exactly one tour
(the perimeter); the all-long factor is among the
disconnected $c'=0$ factors for $b\ge4$ (e.g.\ $S_1$ is a
union of cycles since $A_1=0$).

At $n=2b+1$ there is exactly one tour. Now $q=b+1$: long
edges $(i,i+b)$ for $i=0,\ldots,b$. Vertex $b$ is incident
with both $l_0$ and $l_b$; every other vertex is incident
with at most one long edge. With $d_i=1-l_i$ for
$i=0,\ldots,b$ and $A_j$ as in Lemma~\ref{lem-r2} for $j<b$:
\begin{itemize}
\item Left block $i<b$: $x_i=[i\text{ even}]+(-1)^i A_i$,
$A_i\in\{-1,0\}$; in particular $A_0=d_0=0$, and
$x_{b-1}=-A_{b-1}$.
\item Vertex $b$:
$x_b=p_b-x_{b-1}=(2-l_0-l_b)+A_{b-1}=d_b+A_{b-1}$, using
$d_0=0$. \hfill ($\ast$)
\item Right block: $B_j=x_{b+j}$ for $1\le j\le b-1$
satisfies $B_j+B_{j-1}=1+d_j$ with $B_0=x_b$. Induction gives
$B_j=[j\text{ odd}]+(-1)^j(A_j+x_b)$. Hence
$E_j:=A_j+x_b$ lies in $\{0,1\}$ for $1\le j\le b-1$ (even
$j$: $B_j=E_j$; odd $j$: $B_j=1-E_j$).
\item Boundary at vertex $2b$: $B_{b-1}=x_{2b-1}=2-l_b
=1+d_b$. \hfill ($\ast\ast$)
\end{itemize}

If $x_b=0$, then $E_j=A_j\in\{0,1\}$ forces $A_j=0$ for all
$j\le b-1$, so $d_j=0$ for $j<b$; ($\ast\ast$) at the odd
index $b-1$ gives $1=B_{b-1}=1-E_{b-1}=1$, hence $d_b=0$; and
($\ast$) holds as $0=0+0$. This is the all-long factor. If
$x_b=1$, then ($\ast\ast$) gives
$-A_{b-1}=B_{b-1}=1+d_b$, i.e. $d_b+A_{b-1}=-1$, contradicting
($\ast$) which says $d_b+A_{b-1}=x_b=1$. So this case is
impossible. Hence the all-long factor is the unique
$2$-factor. It is a tour: the blocks
$(2k,2k+1,2k+1+b,2k+2+b)$ for $k=0,\ldots,b/2-1$ followed by
$b$ and back to $0$. The short edges inside blocks are
$x_{2k}=1$ and $B_{2k+1}=1$ (odd $j$, $d=0$, $x_b=0$); all long
edges have $l=1$; the last block ends at $2b$, followed by
the long edges $(2b,b)$ and $(b,0)$; vertex $b$ has
$x_{b-1}=x_b=0$, so its two incident tour edges are exactly
those long edges. The vertex count is $4\cdot(b/2)+1=2b+1$.

At $n=2b+2$ there are at least two tours. Two explicit cycles
(vertices in order, closing back to the start) are:
\begin{align*}
\text{Tour P:}\quad &0,1,\ldots,b-1,\ (2b-1),(2b-2),\ldots,(b+1),\
(2b+1),(2b),\ b.\\
\text{Tour Q:}\quad &0,1,\ldots,b-2,\ (2b-2),(2b-3),\ldots,(b+1),\
(2b+1),(2b),(2b-1),\ (b-1),\ b.
\end{align*}
Check P: short edges along $0,\ldots,b-1$ and along each
descending run; long edges $(b-1,2b-1)$, $(b+1,2b+1)$,
$(2b,b)$, $(b,0)$, all of difference $b$. The vertices listed
are $0,\ldots,b-1$, $b+1,\ldots,2b-1$, $2b+1$, $2b$, $b$: all
$2b+2$ vertices exactly once. Check Q: short edges along
$0,\ldots,b-2$, the descending runs, and $(b-1,b)$; long
edges $(b-2,2b-2)$, $(b+1,2b+1)$, $(2b-1,b-1)$, $(b,0)$.
Vertices: $0,\ldots,b-2$ and $b-1,b$ on the left,
$b+1,\ldots,2b-2$ in the first descending run,
$2b-1,2b,2b+1$ in the second segment: all vertices exactly
once. Both work for $b\ge4$ (the first descending run of Q
has $b-2\ge2$ vertices). P and Q are distinct edge sets: P
uses the long edge $(b,2b)$, while in Q vertex $b$ has
neighbours $b-1$ and $0$ only. Hence
$\mu_{\mathrm{Var}}(1,b)\le2b+2$, and by the cases above
every $n<2b+2$ has at most one tour. Therefore
$\mu_{\mathrm{Var}}(1,b)=2b+2$ for even $b\ge4$.

\subsection[The case b=2]{The case $b=2$}

This is Lemma 4 of \cite{beluhov} (Section 3): $\Pi(1,2,n)$
is Hamiltonian if and only if $n\ge3$, and then has a unique
tour, consisting of the short edges $0$-$1$ and
$(n-2)$-$(n-1)$ together with all long edges. Hence
$\mu_{\mathrm{Var}}(1,2)=\infty$; this settles exception (a)
of Conjecture 2. The arguments above assume even $b\ge4$ and
odd $b\ge3$, respectively, and are not applied at $b=2$. The
formalization in Section~4 does prove this case by its own
left-to-right induction (\texttt{one\_two\_unique}); the
paper proof in this subsection instead recalls Lemma~4 of
\cite{beluhov} and does not reproduce that induction.

\section[Family (c)]{Family (c): $b=a+1$, $a\ge2$}

Fix $a\ge2$, $b=a+1$, $s=a+b=2a+1$, and $N_0=3s=6a+3$. Vertices
are $0,\ldots,n-1$; an $a$-edge is $(i,i+a)$ and a $b$-edge is
$(i,i+b)$. Write $x_i\in\{0,1\}$ for the indicator of the
$a$-edge at $i$ and $y_i\in\{0,1\}$ for the indicator of the
$b$-edge at $i$, with absent edges read as $0$. Write
$X=(1,0)$ and $Y=(0,1)$ for the two binary pairs at a
need-$1$ position, and $(1,1)$, $(0,0)$ for the forced pairs.
We prove that $\Pi(a,a+1,n)$ has at most one tour for every
$n<3(2a+1)$, and exactly two tours at $n=3(2a+1)$. Hence
$\mu_{\mathrm{Var}}(a,a+1)=3(2a+1)$. The proof classifies all
tours at $n=3(2a+1)$ as well.

The argument proceeds as follows. Section~3.2 (Lemmas~\ref{lem-w} and~\ref{lem-wp})
locks any tour with $n>s$ into case~(B) at both ends. For $a\ge3$, Section~3.3
combines the $B_2/B_3$ transfer table with the tail condition (T) to exclude tours
for $n<3s$ other than the known $n=s$ and $n=2s$ cases. Section~3.4 constructs the
two tours at $n=3s$ and shows that the four transfer families contain no other tour.
Section~3.5 treats $a=2$ separately, where the $B_2$ run is empty, by an explicit
finite branch check for $n\le15$.

\subsection{The sweep recurrence}

\begin{lemma}[Sweep]\label{lem-sweep}
Let $n\ge2$. A spanning subgraph is a $2$-factor if and only
if for every vertex $v$,
\begin{equation}\label{eq-sweep}
x_{v-a}+y_{v-b}+x_v+y_v=2,
\end{equation}
with out-of-range indicators read as $0$. Given the choices
at positions $<v$, equation~\eqref{eq-sweep} at $v$ determines
the pair $(x_v,y_v)$ as follows: if both out-edges exist
($v+a<n$ and $v+b<n$), $\mathrm{need}:=2-x_{v-a}-y_{v-b}$ is
$0$, $1$, or $2$ and the pair is $(0,0)$, $X$ or $Y$, $(1,1)$
respectively ($\mathrm{need}<0$ or $>2$ kills the branch); if
only the $a$-edge exists, $x_v=\mathrm{need}$ (need in
$\{0,1\}$ required); if only the $b$-edge exists,
$y_v=\mathrm{need}$; if neither, need must be $0$. Hence
$2$-factors are in bijection with choice sequences of this
sweep.
\end{lemma}

\begin{proof}
Equation~\eqref{eq-sweep} is the degree-$2$ condition at $v$.
The rest is a case read-off.
\end{proof}

Vertices $0,\ldots,a-1$ have only the two upward edges, so
$(x_i,y_i)=(1,1)$ for $i<a$ in every $2$-factor, provided both
out-edges exist, i.e.\ $n\ge2a+1$. Vertex $a$ has $y_a$
unavailable below ($a-b<0$), so need at $a$ is
$2-x_0-0=1$ ($x_0=1$ from the forced block), and $(x_a,y_a)$
is $X$ or $Y$ whenever both out-edges of $a$ exist
($n\ge2a+2$). Write $B_k$ for the block of positions
$[ka,(k+1)a)$, $k\ge0$. The degree condition at a vertex $v$
in $B_{k+1}$ reads its two in-edges from $B_k$ and $B_{k-1}$:
$\mathrm{past}(v):=x_{v-a}+y_{v-a-1}$. In particular the sweep
through $B_{k+1}$ is determined by $B_k$ and $B_{k-1}$
($k\ge1$), except at need-$1$ positions, where one binary
choice is made.

\subsection{The forced swing}

\begin{lemma}[Left end, Lemma W]\label{lem-w}
Let $a\ge2$ and $n\ge2a+2$. In every $2$-factor of
$\Pi(a,a+1,n)$, either
\begin{enumerate}
\item[(A)] $(x_a,y_a)=X$, and then $(x_i,y_i)=(0,0)$ for
$a+1\le i\le2a-1$ and $(x_{2a},y_{2a})=(0,0)$: the set
$\{0,\ldots,2a\}$ is a single cycle (the $s$-cycle), in
particular a union of cycles with no edge to the rest; or
\item[(B)] $(x_a,y_a)=Y$, and then $(x_i,y_i)=(0,0)$ for
$a+1\le i\le2a-1$, and at $v=2a$, $\mathrm{need}=1$: if both
out-edges of $2a$ exist ($n\ge3a+2$) this is a binary position
($(x_{2a},y_{2a})$ is $X$ or $Y$); if only the $a$-edge exists
($n=3a+1$) then $x_{2a}=1$ is forced; if neither out-edge
exists ($n\le3a$) then $\mathrm{need}=1$ cannot be met and
case (B) is impossible (no $2$-factor of type (B) for
$n\le3a$).
\end{enumerate}
In case (B) the internal degrees on $\{0,\ldots,2a\}$
(counting only edges with both ends in $\{0,\ldots,2a\}$)
are: $0,\ldots,a-1$ saturated inside; $a+1,\ldots,2a-1$
saturated from below; $a$ has internal degree $1$, the edge
$(0,a)$; $2a$ has internal degree $1$, the edge $(a-1,2a)$.
The internal graph on $\{0,\ldots,2a\}$ is a single path from
$a$ to $2a$ covering $\{0,\ldots,2a\}$. The crossing edges at
the left end in case (B) are $(a,2a+1)$ (present, since
$y_a=1$) and exactly one of $(2a,3a)$, $(2a,3a+1)$ (the chosen
out-edge of $2a$), whenever those out-edges exist.
\end{lemma}

\begin{proof}
Positions $i<a$: $(1,1)$ by Lemma~\ref{lem-sweep}, only upward
neighbours. At $v=a$: need $=1$, so $(x_a,y_a)$ is $X$ [case
A] or $Y$ [case B]. For $a+1\le v\le2a-1$:
$\mathrm{past}=x_{v-a}+y_{v-b}=x_{v-a}+y_{v-a-1}$, with both
indices in $[0,a-1]$: $x_{v-a}=1$ and $y_{v-a-1}=1$ (forced
block), so $\mathrm{past}=2$, need $=0$,
$(x_v,y_v)=(0,0)$ whenever the out-edges exist; if an
out-edge is absent the same need $=0$ forces the present
indicator to $0$. This holds in both cases.

At $v=2a$: $\mathrm{past}=x_a+y_{a-1}=x_a+1$. Case (A):
$x_a=1$, $\mathrm{past}=2$, need $=0$, hence
$(x_{2a},y_{2a})=(0,0)$. Then vertex $2a$ receives exactly
$(a-1,2a)$ (the $b$-edge $y_{a-1}=1$; difference $a+1=b$, an
edge) and $(a,2a)$ (the $a$-edge $x_a=1$; difference $a$, an
edge): degree $2$ inside $\{0,\ldots,2a\}$. Vertex $a$
receives $(0,a)$ and $(a,2a)$, both inside. Vertices
$a+1,\ldots,2a-1$ receive their two edges from below, all
inside. Vertices $0,\ldots,a-1$ are saturated by the forced
block, all edges inside $\{0,\ldots,2a\}$. Hence every vertex
of $\{0,\ldots,2a\}$ has degree $2$ with all edges inside the
set. It is in fact one cycle: explicitly
$0,a,2a,a-1,2a-1,a-2,2a-2,\ldots,1,a+1$, back to $0$. Check:
consecutive differences are $a$ or $a+1$ ($0\to a$: $a$;
$a\to2a$: $a$; $2a\to a-1$: $a+1$; $j\to j+a$: $a$ for
$j=a-1$ down to $1$; $(j+a)\to(j-1)$: $a+1$; final
$a+1\to0$: $a+1$), the vertices listed are $0,a,2a$ and the
pairs $(j,j+a)$ for $j=1,\ldots,a-1$, i.e.\ $0,\ldots,2a$ each
once, and every listed edge is present: $(0,a)$ forced,
$(a,2a)$ is $x_a=1$, $(a-1,2a)$ is $y_{a-1}=1$, $(j,j+a)$ is
$x_j=1$, $((j+a),j-1)$ is $y_{j-1}=1$ read backward (for
$j\ge2$ the edge $(j-1,j+a)$ has difference $a+1$; for $j=1$
the closing edge $(a+1,0)$ is $y_0=1$). So the cycle is
present, and since every vertex already has degree $2$
inside, this is the whole factor on the set. Case (A) never
occurs in a tour when $n>2a+1$, and at $n=2a+1$ it is the
whole graph.

Case (B): $x_a=0$, $\mathrm{past}(2a)=1$, need $=1$.
Availability at $2a$: both out-edges exist if and only if
$n\ge3a+2$ (then binary: the two options are the edges
$(2a,3a)$ and $(2a,3a+1)$, both $a$/$b$-edges by
construction); only the $a$-edge exists if and only if
$n=3a+1$ (then $x_{2a}=1$ forced, $y_{2a}$ absent); neither
exists if and only if $n\le3a$ (given $n\ge2a+2$; then
need $=1$ with no out-edge kills the branch: case (B) is
impossible for $n\le3a$). The path conclusion below is about
the internal graph on $\{0,\ldots,2a\}$ and holds in all three
subcases whenever the factor exists (for $n\le3a$ vacuously,
since the branch fails at $2a$). Degree tally inside
$\{0,\ldots,2a\}$: vertices $0,\ldots,a-1$ saturated (both
upward edges present, no downward neighbours);
$a+1,\ldots,2a-1$ saturated from below ($(v-a,v)$ and
$(v-a-1,v)$ forced, differences $a$ and $a+1$); vertex $a$ has
internal degree $1$, only $(0,a)$ (its $a$-edge $(a,2a)$ is
absent since $x_a=0$, and its $b$-edge $(a,2a+1)$ leaves the
set); vertex $2a$ has internal degree $1$, only $(a-1,2a)$
(difference $a+1=b$, present since $y_{a-1}=1$; its out-edges
leave the set or are absent).

Single-path claim. The internal graph has maximum degree
$\le2$, exactly two vertices of degree $1$ ($a$ and $2a$), all
others of degree $2$; it is a disjoint union of paths and
cycles. We exclude a cycle component disjoint from the
$a\ldots 2a$ path. Suppose $C$ is a cycle component,
disjoint from $a$ and $2a$, and let $w$ be its largest vertex.
Both edges of $w$ lie in $C$, hence go to vertices $\le w$.
The neighbours of $w$ lie among $w-a$, $w-a-1$ (downward) and
$w+a$, $w+a+1$ (upward), and upward neighbours exceed $w$, so
both edges of $w$ are downward: $(w-a,w)$ and $(w-a-1,w)$ are
present. Hence $w\ge a+1$ and $w\le2a-1$ ($w\ne2a$ by
assumption), so $w-a$ is in $[1,a-1]$, in the forced block,
with pair $(1,1)$: its $b$-edge $(w-a,w+1)$ is therefore
present in the internal graph. So $w+1$ lies in the same
component as $w-a$, hence in $C$, contradicting maximality of
$w$. Therefore no cycle component exists; the internal graph
is a single path with endpoints the unique degree-$1$
vertices $a$ and $2a$. In a tour, the two crossing edges
$(a,2a+1)$ and the chosen out-edge of $2a$ join the ends of
this path to the rest.
\end{proof}

In a tour with $n>s$, case (B) of Lemma~\ref{lem-w} holds:
$x_a=0$, $y_a=1$, $(x_i,y_i)=(0,0)$ for
$a+1\le i\le2a-1$. (Case A disconnects $\{0,\ldots,2a\}$.)

\begin{lemma}[Right end, mirror, Lemma W$'$]\label{lem-wp}
Let $a\ge2$ and $n\ge2a+2$. The reflection $r(v)=n-1-v$ is a
graph automorphism of $\Pi(a,a+1,n)$: it sends an $a$-edge
$(i,i+a)$ to the $a$-edge $(n-1-i-a,n-1-i)$ (difference $a$)
and a $b$-edge $(i,i+b)$ to the $b$-edge
$(n-1-i-b,n-1-i)$ (difference $b$). For a $2$-factor with
indicators $(x_i,y_i)$, the reflected $2$-factor has
indicators, for $0\le i\le n-1$,
$x'_i=x_{n-1-a-i}$, $y'_i=y_{n-1-b-i}=y_{n-2-a-i}$,
out-of-range indices read $0$. Indeed $x'_i=1$ if and only if
the edge $(i,i+a)$ is the reflection of the original $a$-edge
$(n-1-a-i,n-1-i)$, whose indicator is $x_{n-1-a-i}$; similarly
$y'_i=1$ if and only if $y_{n-1-b-i}=1$ originally.
Reflection preserves degree $2$ and connectivity, hence
sends $2$-factors to $2$-factors and tours to tours. Applying
Lemma~\ref{lem-w} to $(x',y')$ and translating back gives, in
every $2$-factor, either mirror case (A) or mirror case (B)
at the right end, as follows. Unwinding case~(B) of Lemma~\ref{lem-w}
[$(x'_i,y'_i)=(1,1)$ for $i<a$; $(x'_a,y'_a)=(0,1)$; $(0,0)$
for $a+1\le i\le2a-1$; binary at $2a$] via
$x'_i=x_{n-1-a-i}$, $y'_i=y_{n-1-b-i}$:
\begin{itemize}
\item (forced block, $i<a$): $x_j=1$ for $j$ in
$[n-2a,n-1-a]$ ($a$-edge starts; the $a$-edges
$(j,j+a)$ for $j$ in $[n-2a,n-a-1]$ are present, and
$(n-1-a,n-1)$ is present); $y_j=1$ for $j$ in
$[n-2a-1,n-a-2]$ ($b$-edge starts; the $b$-edges $(j,j+b)$
for those $j$ are present, in particular $y_{n-2a-1}=1$,
i.e.\ the $b$-edge $(n-2a-1,n-a)$ is present, difference
$a+1$).
\item (reflected position $a$): $x'_a=x_{n-1-a-a}
=x_{n-2a-1}=0$; $y'_a=y_{n-1-b-a}=y_{n-2a-2}=1$. In original
edges: the $a$-edge $(n-2a-1,n-a-1)$ (difference $a$) is
absent (whenever that edge exists, i.e.\ $n-2a-1+a<n$, i.e.\
always for $a\ge1$ since $n-a-1<n$; the indicator statement
$x_{n-2a-1}=0$ is unconditional), and the $b$-edge
$(n-2a-2,n-a-1)$ (difference $a+1$) is present (indicator
statement $y_{n-2a-2}=1$ unconditional; the edge itself exists
if and only if $n-a-1<n$, always).
\item (reflected zero block, $a+1\le i\le2a-1$): $x_j=0$ for
$j$ in $[n-3a,n-2a-2]$ (at $j=n-2a-2$ this is $x'_{a+1}=0$);
$y_j=0$ for $j$ in $[n-3a-1,n-2a-3]$ (from $y'_i=0$,
$a+1\le i\le2a-1$).
\item (reflected position $2a$): need $=1$ at the reflected
position $2a$. In original coordinates the second crossing
edge into the top block $\{n-2a-1,\ldots,n-1\}$ is exactly one
of $(n-3a-1,n-2a-1)$ ($a$-edge, indicator $x_{n-3a-1}$) and
$(n-3a-2,n-2a-1)$ ($b$-edge, indicator $y_{n-3a-2}$), whenever
those starts exist (starts $\ge0$). Boundary: for all
$n\le3a$ the reflected position $2a$ has neither out-edge
(Lemma~\ref{lem-w} boundary), so mirror case (B) is
impossible for $n\le3a$ and the ``exactly one'' conclusion
below does not apply; indeed for $n<3a+1$ both crossing
starts $n-3a-1$ and $n-3a-2$ are negative, so neither crossing
edge exists (the indicator statements are unconditional; the
edge-existence statements are conditional on the start being
$\ge0$).
\end{itemize}
Mirror case (A) [$(x'_a,y'_a)=(1,0)$] gives
$x_{n-2a-1}=1$, $y_{n-2a-2}=0$, and the top block
$\{n-2a-1,\ldots,n-1\}$ is the reflected $s$-cycle with no
crossing edges. In particular, in mirror case (B) the pair at
start $n-2a-1$ in original coordinates is
$(x_{n-2a-1},y_{n-2a-1})=(0,1)$: $a$-edge
$(n-2a-1,n-a-1)$ absent, $b$-edge $(n-2a-1,n-a)$ present.
\end{lemma}

\begin{proof}
Each line is the definition $x'_i=x_{n-1-a-i}$,
$y'_i=y_{n-1-b-i}$ evaluated at the stated $i$. For instance
$x_j=1$ for $j$ in $[n-2a,n-1-a]$: $j=n-1-a-i$ with $i$ in
$[0,a)$ gives $j$ in $[n-2a,n-1-a]$, and $x'_i=1$ by the
forced block. The other lines are identical computations.
\end{proof}

Every edge displayed above has difference $a$ or $a+1$:
$(n-2a-1,n-a)$: $a+1$; $(n-2a-1,n-a-1)$: $a$;
$(n-2a-2,n-a-1)$: $a+1$; $(n-3a-1,n-2a-1)$: $a$;
$(n-3a-2,n-2a-1)$: $a+1$.

In a tour with $n>s$, mirror case (B) holds:
$(x_{n-2a-1},y_{n-2a-1})=(0,1)$, $y_{n-2a-2}=1$, $x_{n-2a}=1$,
$x_{n-2a-2}=0$, and the top block
$\{n-2a-1,\ldots,n-1\}$ is joined to the rest by exactly two
edges: the $b$-edge $(n-2a-2,n-a-1)$ (lower end outside the
block) and the chosen edge into $n-2a-1$, one of
$(n-3a-1,n-2a-1)$, $(n-3a-2,n-2a-1)$. The $b$-edge
$(n-2a-1,n-a)$ is internal to the block. (Boundary caveat as
in Lemma~\ref{lem-wp}: for $n\le3a$ mirror case (B) is
impossible, so this corollary is vacuous there; no later use
is at $n\le3a$.)

\subsection[Below the threshold]{Below the threshold ($a\ge3$): transfer table and tail bound}

Let $a\ge3$ ($a=2$ is Section 3.5). For $n\le s$: if $n\le a+1$,
vertex $0$ has at most one neighbour, so no $2$-factor. Let
$a+2\le n<s=2a+1$. Vertex $v=n-1-a$ ($\le a-1$, $\ge1$ since
$n\ge a+2$). Its graph neighbours: downward
$v-a=n-1-2a<0$ and $v-b=n-2-2a<0$ (since $n<2a+1$); upward
$(v,v+a)=(n-1-a,n-1)$ inside the board, and $(v,v+b)$ with
$v+b=n$: outside. So $v$ has graph degree $1$: no $2$-factor
exists for $n<s$. At $n=s=2a+1$ the graph itself is
$2$-regular and connected (Lemma 1 of \cite{beluhov}), hence
the unique $2$-factor and a tour. At most one tour for
$n\le s$.

For $s<n<2s$ assume a tour; $n>s$, so both ends are case (B).
Lemma~\ref{lem-wp} requires $y_{n-2a-2}=1$ and
$x_{n-2a-1}=0$. Here $n<2s=4a+2$. Case $n\le3a$:
$n-2a-1\le a-1$. For $i\le a-1$, $i+b\le2a<n$ (since
$n\ge2a+2$, as $n>s$), so both out-edges of $i$ exist and
$(x_i,y_i)=(1,1)$; in particular $x_{n-2a-1}=1$, contradicting
Lemma~\ref{lem-wp}. Case $3a+3\le n\le4a+1$:
$s_1=n-2a-2$ lies in $[a+1,2a-1]$, the $B_1$ zero block
(Lemma~\ref{lem-w}): $y_{s_1}=0$, contradicting
Lemma~\ref{lem-wp}. Case $n=3a+1$: $s_1=a-1$ ($y=1$, consistent),
$n-2a-1=a$ ($x_a=0$, consistent). Tail: vertex $n-1=3a$ has no
out-edges (($3a)+a=4a\ge3a+1$ for $a\ge1$, absent; $b$
likewise), so needs $\mathrm{past}(3a)=x_{2a}+y_{2a-1}=2$;
$y_{2a-1}=0$ ($B_1$ zero block), $x_{2a}\le1$: past $\le1$.
Contradiction. Case $n=3a+2$: $s_1=a$ ($y_a=1$, consistent),
$n-2a-1=a+1$ ($x=0$, consistent). Tail vertices $n-1=3a+1$ and
$n-2=3a$ have no out-edges (same computation). Need
$\mathrm{past}(3a+1)=x_{2a+1}+y_{2a}=2$ and
$\mathrm{past}(3a)=x_{2a}+y_{2a-1}=x_{2a}=2$ (since
$y_{2a-1}=0$). The second already needs $x_{2a}=2$:
impossible. Contradiction. Case (A) ends disconnect
(Lemmas~\ref{lem-w} and~\ref{lem-wp}). Hence no tour for
$s<n<2s$, $a\ge3$.

\paragraph{Transfer table through $B_2$ and $B_3$.} Assume a factor with both
ends case (B) (necessary for a tour with $n>s$). From
Lemma~\ref{lem-w}: $B_0=(1,1)^a$, position $a$ is $Y$, $B_1$
positions $a+1,\ldots,2a-1$ are $(0,0)$. For $v$ in $B_2$,
$\mathrm{past}(v)=x_{v-a}+y_{v-a-1}$:
\begin{itemize}
\item $t=0$ ($v=2a$): $x_a+y_{a-1}=0+1=1$, need $1$: choice
$\phi\in\{X,Y\}$.
\item $t=1$ ($v=2a+1$): $x_{a+1}+y_a=0+1=1$, need $1$: choice
$\psi\in\{X,Y\}$.
\item $t\ge2$: $x_{a+t}=0$ ($B_1$ zero), $y_{a+t-1}=0$ for
$t\ge2$ (start $\ge a+1$, zero block; at $t=2$ the start is
$a+1$), past $=0$, need $2$: forced $(1,1)$.
\end{itemize}
So $B_2=(\phi,\psi,(1,1),\ldots,(1,1))$ with $a-2$ copies.
Complete $B_2$ table: four cases $(\phi,\psi)\in\{X,Y\}^2$.

For $B_3$, $\mathrm{past}(3a+t)=x_{2a+t}+y_{2a+t-1}$ (with
$y_{2a-1}=0$ from $B_1$):
\begin{itemize}
\item $(Y,Y)$: $B_2$ $x=(0,0,1,\ldots)$, $y=(1,1,1,\ldots)$.
$t=0$: past $0+0=0$, need $2\to(1,1)$. $t=1$: past $0+1=1$,
need $1$: choice $\theta$. $t\ge2$: past $1+1=2$, need
$0\to(0,0)$.
\item $(X,X)$: $B_2$ $x=(1,1,1,\ldots)$, $y=(0,0,1,\ldots)$.
$t=0$: past $1+0=1$, need $1$: choice $\theta_0$. $t=1$: past
$1+0=1$, need $1$: $\theta_1$. $t=2$: past $1+0=1$
($x_{2a+2}=1$, $y_{2a+1}=0$), need $1$: $\theta_2$. $t\ge3$:
past $1+1=2\to(0,0)$.
\item $(X,Y)$: $B_2$ $x=(1,0,1,\ldots)$, $y=(0,1,1,\ldots)$.
$t=0$: past $1+0=1$: choice $\theta$ (at $3a$). $t=1$: past
$0+0=0\to(1,1)$. $t\ge2$: $t=2$: past
$x_{2a+2}+y_{2a+1}=1+1=2\to(0,0)$; $t\ge3$: $(0,0)$.
\item $(Y,X)$: $B_2$ $x=(0,1,1,\ldots)$, $y=(1,0,1,\ldots)$.
$t=0$: past $0+0=0\to(1,1)$. $t=1$: past $1+1=2\to(0,0)$.
$t=2$: past $1+0=1$: choice $\theta_2$. $t\ge3$: past
$1+1=2\to(0,0)$.
\end{itemize}
This is the $B_3$ table. (For $a=3$ the $t\ge3$ rows are
vacuous inside $B_3$; Section 3.3 uses $t\le2$ values and the
$B_2$ $(1,1)$ run $t\ge2$, nonempty for $a\ge3$, plus $B_4$
pasts at $t=0,1,2$ which are two-term sums of displayed
values. Where a run $t\ge3$ is needed (Range C, $a\ge4$) it
is flagged.)

Transfer-state formulation. The state at the cut after
position $v$ is the sequence of crossing indicators that will
serve as pasts for future vertices:
$(x_{v-a+1},\ldots,x_v)$ and $(y_{v-a},\ldots,y_{v-1})$.
Lemma~\ref{lem-sweep}: the next vertex's need is
$2-x_{v+1-a}-y_{v-a}$, and the new pair is appended, shifting
the window. The tables above are the transitions of this
state through $B_2$ and $B_3$ given the state after $B_1$
($x$-window: $x_a=0$ in case (B),
$x_{a+1,\ldots,2a-1}=0$; $y$-window at $v=2a-1$:
$(y_{a-1},\ldots,y_{2a-2})=(1,0,\ldots,0)$ \textendash{} $y_a=1$
is not in this window; $y_a$ enters only as the $y_{a-1}$ term
read at $v=2a$, next step). The transition depends on $a$ only
through the lengths of the constant runs: $B_2$ has $a-2$
copies of $(1,1)$; $B_3$ is constant $(0,0)$ beyond $t=2$
(resp.\ $t=1$). All non-constant positions are $t=0,1,2$ in
each block, independent of $a$. This uniformity is what
Section 3.3 uses: every past bound there is a two-term sum of
displayed values at $t\le2$ or in the constant runs.

\paragraph{Tail past bound and the regime $2s<n<3s$.} Let $a\ge3$ and
$2s<n<3s$. No $2$-factor with both ends in case (B) exists.
(Factors with an end in case (A) are disconnected by
Lemmas~\ref{lem-w} and~\ref{lem-wp}, so there is no tour in
$(2s,3s)$ at all.)

Lemma~\ref{lem-wp} requires, with $s_1:=n-2a-2$,
$y_{s_1}=1$, $x_{s_1+1}=0$, $x_{s_1+2}=1$. \hfill ($\dagger$)
For $n>2s=4a+2$, $s_1>2a$. Every tail vertex $v$ with
$n-a\le v\le n-1$ has no out-edges: ($v+a\ge n$ since
$v\ge n-a$; $v+b\ge n+1>n$). Hence by Lemma~\ref{lem-sweep},
$\mathrm{past}(v)=2$ for all $v$ in $[n-a,n-1]$, \hfill (T)
where $\mathrm{past}(v)=x_{v-a}+y_{v-a-1}$. The needed pasts
at $v=4a,4a+1,4a+2$ are two-term sums of $B_3$ values:
$\mathrm{past}(4a)=x_{3a}+y_{3a-1}$ ($y_{3a-1}=1$: $B_2$ last
position $2a+(a-1)$, pair $(1,1)$ for $a\ge3$ since
$a-1\ge2$); $\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}$;
$\mathrm{past}(4a+2)=x_{3a+2}+y_{3a+1}$.

\paragraph{Range A ($4a+3\le n\le5a$).} Then $s_1+1=n-2a-1$ lies in
$[2a+2,3a-1]$, inside the $B_2$ $(1,1)$ run, so
$x_{s_1+1}=1$, contradicting ($\dagger$). (Run positions
$2a+2,\ldots,3a-1$ are $t=2,\ldots,a-1$, nonempty for
$a\ge3$.)

\paragraph{Range B ($5a+1\le n\le5a+3$).} Then $s_1$ is in
$\{3a-1,3a,3a+1\}$, $s_1+1$ in $\{3a,3a+1,3a+2\}$. ($\dagger$)
requires $x_{s_1+1}=0$, $y_{s_1}=1$. From the $B_3$ table:
$(Y,Y)$: $B_3=(11,\theta,00\ldots)$. $n=5a+1$: $x_{3a}=1$
kills. $n=5a+2$: $x_{3a+1}$ is $\theta$'s $x$: survives if and
only if $\theta=Y$. $n=5a+3$: $x_{3a+2}=0$, consistent; $y_{3a+1}$ is
$\theta$'s $y=1$ if and only if $\theta=Y$. $(X,X)$:
$B_3=(\theta_0,\theta_1,\theta_2,00\ldots)$. $n=5a+1$:
survives if and only if $\theta_0=Y$ ($x_{3a}=0$). $n=5a+2$:
survives if and only if $\theta_1=Y$ ($x_{3a+1}=0$) and
$\theta_0=Y$ ($y_{3a}=1$). $n=5a+3$: survives if and only if
$\theta_2=Y$ ($x_{3a+2}=0$) and $\theta_1=Y$ ($y_{3a+1}=1$).
$(X,Y)$: $B_3=(\theta,11,00\ldots)$. $n=5a+1$: survives if
and only if $\theta=Y$. $n=5a+2$: $x_{3a+1}=1$ kills.
$n=5a+3$: $x_{3a+2}=0$, $y_{3a+1}=1$: survives. $(Y,X)$:
$B_3=(11,00,\theta_2,00\ldots)$. $n=5a+1$: $x_{3a}=1$ kills.
$n=5a+2$: $x_{3a+1}=0$, $y_{3a}=1$: survives. $n=5a+3$:
$y_{3a+1}=0$ kills.

Survivors and their tail kills (each kill is (T) at a named
$v\ge n-a$, evaluated from displayed pasts; write $q_t$ for
the pair at $4a+t$). Availability reminder: at $n=5a+1$
vertex $4a$ is $a$-only (its $b$-edge $(4a,5a+1)$ is absent),
at $n=5a+2$ vertex $4a+1$ is $a$-only, at $n=5a+3$ vertex
$4a+2$ is $a$-only; at the other two $n$ in each case the
named vertex may be both-out. Every kill below uses only
$x\le1$ (or forced $x=\mathrm{need}$), so the $a$-only
positions give the same bounds; ``binary'' below means
both-out where both out-edges exist, and is replaced by the
$a$-only forced value otherwise (the bounds are unchanged).

$n=5a+1$, survivors $(X,X,\theta_0=Y)$ and $(X,Y,\theta=Y)$.
(T) at $v=n-1=5a$: $\mathrm{past}(5a)=x_{4a}+y_{4a-1}=2$.
$y_{4a-1}$ is the $y$-value at $B_3$ position $t=a-1$: for
$a\ge4$, $t\ge3$, $(0,0)$ run: $y=0$. $\mathrm{past}(4a)
=x_{3a}+1$: both survivors have $x_{3a}=0$ ($\theta_0=Y$
resp.\ $\theta=Y$ at $3a$), so $\mathrm{past}(4a)=1$: at $4a$
($a$-only here) $x_{4a}=1$ forced, in any case $x_{4a}\le1$.
Hence $\mathrm{past}(5a)\le1$: fails. For $a=3$: $4a-1=11
=3a+2$. $(X,Y,\theta=Y)$: $B_3=(Y,11,00)$: $y_{11}=0$: same
kill. $(X,X,\theta_0=Y)$: $y_{11}$ is $\theta_2$'s $y$. If
$\theta_2=X$: $y_{11}=0$: same kill via (T) at $5a$. If
$\theta_2=Y$: (T) at $v=n-2=14$ ($14\ge n-a=13$):
$\mathrm{past}(14)=x_{11}+y_{10}$: $x_{11}=0$ ($\theta_2=Y$
at $11$), $y_{10}$ is $\theta_1$'s $y\le1$: sum $\le1$: fails.

$n=5a+2$, survivors $(Y,Y,\theta=Y)$,
$(X,X,\theta_0=\theta_1=Y)$, $(Y,X)$. (T) at $v=n-1=5a+1$:
$\mathrm{past}(5a+1)=x_{4a+1}+y_{4a}=2$. (T) at $v=n-2=5a$:
$\mathrm{past}(5a)=x_{4a}+y_{4a-1}=2$. $(Y,Y,\theta=Y)$:
$\mathrm{past}(4a)=1+1=2\to(0,0)$ at $4a$: $y_{4a}=0$.
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=0+1=1\to$ at $4a+1$
($a$-only here) $x_{4a+1}=1$ forced, in any case
$x_{4a+1}\le1$. (T) at $5a+1$: past $=x_{4a+1}+0\le1$: fails.
$(Y,X)$: $\mathrm{past}(4a)=1+1=2\to(0,0)$: $y_{4a}=0$.
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=0+1=1\to$ $a$-only forced
$x_{4a+1}=1$, in any case $\le1$. (T) at $5a+1\le1$: fails.
$(X,X,\theta_0=\theta_1=Y)$: $\mathrm{past}(4a)=0+1=1\to$
binary at $4a$ (both out here, $n=5a+2$).
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=0+1=1\to$ $a$-only at
$4a+1$: $x_{4a+1}=1$ forced ($y_{4a+1}$ absent, read $0$).
(T) at $5a+1$ needs $x_{4a+1}=1$ (satisfied, forced) and
$y_{4a}=1$ ($Y$ choice at $4a$, hence $x_{4a}=0$). (T) at
$5a$ needs $x_{4a}+y_{4a-1}=0+y_{4a-1}\le1$: fails (any
$y\le1$).

$n=5a+3$, survivors $(Y,Y,\theta=Y)$,
$(X,X,\theta_1=\theta_2=Y)$, $(X,Y)$. (T) at $v=n-1=5a+2$:
$\mathrm{past}(5a+2)=x_{4a+2}+y_{4a+1}=2$. (T) at
$v=n-2=5a+1$: $\mathrm{past}(5a+1)=x_{4a+1}+y_{4a}=2$.
$(Y,Y,\theta=Y)$: $\mathrm{past}(4a)=2\to(0,0)$ at $4a$:
$x_{4a}=0$, $y_{4a}=0$. $\mathrm{past}(4a+1)=0+1=1$ binary at
$4a+1$. (T) at $5a+1$: $x_{4a+1}+0\le1$: fails.
$(X,Y,\theta=Y)$ [survivor condition $\theta=Y$ at $3a$]:
$\mathrm{past}(4a)=x_{3a}+1=0+1=1$ binary at $4a$.
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=1+1=2\to(0,0)$ at $4a+1$:
$x_{4a+1}=0$. (T) at $5a+1$: $0+y_{4a}\le1$: fails.
$(X,X,\theta_1=\theta_2=Y)$:
$\mathrm{past}(4a+2)=x_{3a+2}+y_{3a+1}=0+1=1$ at $4a+2$
($a$-only here: $x_{4a+2}=1$ forced, $y_{4a+2}$ absent).
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=0+(\theta_0$'s $y)$.
$\mathrm{past}(4a)=(\theta_0$'s $x)+1$. $\theta_0=X$:
$\mathrm{past}(4a)=2\to(0,0)$ at $4a$: $y_{4a}=0$.
$\mathrm{past}(4a+1)=0+0=0\to(1,1)$ at $4a+1$: $x_{4a+1}=1$.
(T) at $5a+1$: $1+0=1$: fails. $\theta_0=Y$:
$\mathrm{past}(4a)=1$ binary at $4a$.
$\mathrm{past}(4a+1)=0+1=1$ binary at $4a+1$. (T) at $5a+2$
needs $x_{4a+2}=1$ ($X$ at $4a+2$) and $y_{4a+1}=1$ ($Y$ at
$4a+1$, hence $x_{4a+1}=0$). (T) at $5a+1$: $0+y_{4a}=2$
impossible. Fails.

\paragraph{Range C ($5a+4\le n<6a+3$).} Then $s_1\ge3a+2$ and ($\dagger$)
requires $y_{s_1}=1$. The kill is (T) at $v=n-a+1$ (the (T) at
$v=n-a$ itself is satisfied by ($\dagger$),
$\mathrm{past}(n-a)=x_{n-2a}+y_{n-2a-1}=1+1=2$, and is not
used). $\mathrm{past}(n-a+1)=x_{n-2a+1}+y_{n-2a}=2$ is
required. By the Lemma~\ref{lem-wp} forced block $x_j=1$ for
$j$ in $[n-2a,n-1-a]$, in particular $x_{n-2a+1}=1$ (since
$n-2a+1\le n-1-a$ if and only if $a\ge2$). Hence (T) at
$n-a+1$ needs $y_{n-2a}=1$, where $n-2a=s_1+2\ge3a+4$. For
$a\ge4$ with $s_1+2\le4a-1$ ($n\le6a+1$), $s_1+2$ lies in the
$B_3$ $(0,0)$ run $t\ge3$, so $y_{n-2a}=0$: contradiction. The
remaining values $n=6a$ ($s_1+2=4a$), $n=6a+1$
($s_1+2=4a+1$), $n=6a+2$ ($s_1+2=4a+2$) lie in $B_4$ and are
handled by the case displays below; the uniform form of the
kill for $5a+4\le n\le6a-1$ is: (T) at $n-a+1$ needs
$y_{n-2a}=1$, but $\mathrm{past}(n-2a)=x_{n-3a}+y_{n-3a-1}\ge1$
(for $5a+4\le n\le6a-1$, $n-3a$ lies in $[2a+4,3a-1]$, inside
the $B_2$ $(1,1)$ run, so $x_{n-3a}=1$), hence
$\mathrm{past}(n-2a)$ is $1$ with binary choice or $2$ with
$(0,0)$; $y_{n-2a}=1$ then forces $x_{n-2a}=0$ (binary $Y$)
or $y_{n-2a}=0$ ($(0,0)$), contradicting
Lemma~\ref{lem-wp}'s $x_{n-2a}=1$ in the first case and (T)
in the second. $n=6a+2$ by cases: ($\dagger$) at $n=6a+2$:
$y_{4a}=1$ ($s_1=4a$), $x_{4a+1}=0$, $x_{4a+2}=1$. (T) at
$v=n-a+1=5a+3$: $\mathrm{past}=x_{4a+3}+y_{4a+2}=2$. $(Y,Y)$:
$\mathrm{past}(4a)=2\to y_{4a}=0$: fails by ($\dagger$).
$(Y,X)$: $\mathrm{past}(4a)=2\to y_{4a}=0$: fails by
($\dagger$). $(X,Y)$: $\mathrm{past}(4a)=(\theta$'s $x)+1$:
$\theta=X$: $2\to y=0$ fails. $\theta=Y$: $\mathrm{past}=1$
binary at $4a$, $y_{4a}=1$ if and only if $Y$ choice.
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=1+1=2$ ($\theta=Y$)
$\to(0,0)$ at $4a+1$: $x=0$, consistent ($\dagger$).
$\mathrm{past}(4a+2)=x_{3a+2}+y_{3a+1}=0+1=1$ binary at
$4a+2$; ($\dagger$) $x_{4a+2}=1$ if and only if $X$ choice
($y=0$). (T) at $5a+3$: $\mathrm{past}=x_{4a+3}+y_{4a+2}
=x_{4a+3}+0\le1$: fails. $(X,X)$:
$\mathrm{past}(4a)=(\theta_0$'s $x)+1$: $\theta_0=X$:
$2\to y_{4a}=0$ fails. $\theta_0=Y$: past $=1$ binary, $y=1$
if and only if $Y$ choice ($x_{4a}=0$).
$\mathrm{past}(4a+1)=(\theta_1$'s $x)+1$ ($y_{3a}=1$ by
$\theta_0=Y$): $\theta_1=X$: $2\to(0,0)$ at $4a+1$: $x=0$, consistent. $\mathrm{past}(4a+2)=(\theta_2$'s $x)+(\theta_1$'s $y=0)$:
($\dagger$) $x=1$: $\theta_2=X$: past $=1$ binary $X$ ($y=0$);
$\theta_2=Y$: past $=0\to(1,1)$ ($y=1$). (T) at $5a+3$:
past $=x_{4a+3}+y_{4a+2}$: $\theta_2=X$: $y=0$: $\le1$ fails.
$\theta_2=Y$: $y_{4a+2}=1$: needs $x_{4a+3}=1$:
$\mathrm{past}(4a+3)=x_{3a+3}+y_{3a+2}=0+1=1$ binary at
$4a+3$, $X$ possible. (T) at $v=n-1=6a+1$:
$\mathrm{past}=x_{5a+1}+y_{5a}$: $\mathrm{past}(5a)
=x_{4a}+y_{4a-1}=0+0=0$ ($x_{4a}=0$ by $Y$ choice;
$y_{4a-1}=0$ run $t=a-1\ge3$ for $a\ge4$) $\to(1,1)$ at $5a$:
$y_{5a}=1$, $x_{5a}=1$. $\mathrm{past}(5a+1)=x_{4a+1}+y_{4a}
=0+1=1$ at $5a+1$: $5a+1$ is $a$-only at $n=6a+2$ (b-edge
lands at $n$); the forced value $x=1$, $y=0$ coincides with
the $X$ choice used below, so the argument is unchanged.
(T) at $6a+1$ needs $x_{5a+1}=1$ ($X$ forced, $y=0$). (T) at
$v=n-2=6a$: $\mathrm{past}=x_{5a}+y_{5a-1}=1+y_{5a-1}$:
$y_{5a-1}$ at $B_4$ $t=a-1$: $\mathrm{past}(5a-1)
=x_{4a-1}+y_{4a-2}=0+0=0$ (run, $a\ge5$) $\to(1,1)$: $y=1$:
(T) holds at $6a$. (T) at $v=5a+3$ ($n-a+1$) needs
$x_{4a+3}=1$ ($X$ choice, done). Vertex $v=5a+4$ (in (T)
range since $\ge n-a=5a+2$):
$\mathrm{past}=x_{4a+4}+y_{4a+3}$: $y_{4a+3}=0$ ($X$ choice):
past $=x_{4a+4}\le1$: fails. (For $a=4$: $5a-1=19=4a+3$:
$y_{19}=0$ by $X$ choice at $19$: (T) at $6a=24$:
$\mathrm{past}=x_{20}+y_{19}=1+0=1$: fails even earlier. For
$a=3$: see below.) And $n=6a+2$, $\theta_1=Y$ subcase of
$(X,X)$: $\mathrm{past}(4a+1)=0+1=1$ binary at $4a+1$, $x=0$
if and only if $Y$ ($y=1$). $\mathrm{past}(4a+2)=(\theta_2$'s
$x)+1$ ($y_{3a+1}=1$): $\theta_2=X$: $2\to(0,0)$:
$x_{4a+2}=0$ fails by ($\dagger$). $\theta_2=Y$:
$\mathrm{past}=1$ binary, $x=1$ if and only if $X$
($y_{4a+2}=0$). (T) at $5a+3$:
$\mathrm{past}=x_{4a+3}+0\le1$: fails. Range C, $n=6a+2$
complete for $a\ge4$.

Range C, $5a+4\le n\le6a+1$ ($a\ge4$): the (T) at $n-a+1$
kill above: needs $y_{n-2a}=1$ with $n-2a=s_1+2$ in
$[3a+4,4a+1]$. If $s_1+2\le4a-1$: $B_3$ run ($t\ge3$) gives
$y=0$. If $s_1+2=4a$ ($n=6a$) or $4a+1$ ($n=6a+1$): $y_{4a}$
resp.\ $y_{4a+1}$ from $B_4$ pasts:
$\mathrm{past}(4a)=(\theta_0$'s $x)+1$ resp.\
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}$: $y_{4a}=1$ requires
$\mathrm{past}(4a)=1$ with $Y$ choice ($\theta_0=Y$ in
$(X,X)$/$(X,Y)$ cases; impossible in $(Y,Y)$, $(Y,X)$ where
$\mathrm{past}(4a)=2$) or $\mathrm{past}(4a)=0$ (never:
$\mathrm{past}(4a)\ge1$ since $y_{3a-1}=1$). So survivors at
$n=6a$: $(X,Y,\theta=Y,Y$ at $4a)$, $(X,X,\theta_0=Y,Y$ at
$4a)$. Kill by (T) at $v=n-a+2=5a+2$
($\mathrm{past}=x_{4a+2}+y_{4a+1}=2$): $y_{4a+1}$:
$\mathrm{past}(4a+1)$: $(X,Y,\theta=Y)$: $2\to(0,0)$:
$y_{4a+1}=0$: $\mathrm{past}=x_{4a+2}\le1$: fails.
$(X,X,\theta_0=Y)$: $\mathrm{past}(4a+1)=(\theta_1$'s $x)+1$:
$\theta_1=X$: $2\to y=0$: fails identically. $\theta_1=Y$:
$\mathrm{past}=1$ binary: $y_{4a+1}=1$ if and only if $Y$
($x=0$): $\mathrm{past}(5a+2)=x_{4a+2}+1=2$ needs
$x_{4a+2}=1$: $\mathrm{past}(4a+2)=(\theta_2$'s $x)+1$:
$\theta_2=X$: $2\to(0,0)$: $x=0$: fails. $\theta_2=Y$:
$\mathrm{past}=1$ binary, $X$ choice $x=1$, $y_{4a+2}=0$.
(T) at $v=n-a+3=5a+3$: $\mathrm{past}=x_{4a+3}+y_{4a+2}
=x_{4a+3}+0\le1$: fails ($5a+3\ge n-a=5a$ for $a\ge3$: in (T)
range). $n=6a+1$ ($s_1+2=4a+1$): (T) at $n-a+1=5a+2$ needs
$y_{4a+1}=1$: $\mathrm{past}(4a+1)=1$ with $Y$ choice.
Cases: $(Y,Y)$: $\mathrm{past}(4a+1)=(\theta$'s $x)+1$:
$\theta=Y$: $1$ binary $Y$ possible. $(Y,X)$:
$\mathrm{past}(4a+1)=1$ binary $Y$ possible. $(X,Y)$:
$\mathrm{past}(4a+1)=1+(\theta$'s $y)$: $\theta=X$: $1$
binary $Y$ possible; $\theta=Y$: $2\to y=0$ fails. $(X,X)$:
$\mathrm{past}(4a+1)=(\theta_1$'s $x)+(\theta_0$'s $y)=1$
possibilities survive. Kill all by (T) at $v=n-a+2=5a+3$:
$\mathrm{past}=x_{4a+3}+y_{4a+2}=2$. $y_{4a+2}$:
$\mathrm{past}(4a+2)$ per case: $(Y,Y,\theta=Y)$:
$\mathrm{past}(4a+2)=0+1=1$ binary; $y=1$ if and only if $Y$
($x=0$). $\mathrm{past}(4a+3)=0+0=0$ ($y_{3a+2}=0$)
$\to(1,1)$: $x=1$. (T) at $5a+3$: $1+y_{4a+2}$: $=2$ if and
only if $Y$ at $4a+2$. (T) at $v=n-1=6a$:
$\mathrm{past}=x_{5a}+y_{5a-1}$: $\mathrm{past}(5a)
=x_{4a}+y_{4a-1}$: $\mathrm{past}(4a)=2\to(0,0)$ at $4a$:
$x=0$; $y_{4a-1}=0$ (run): $\mathrm{past}(5a)=0\to(1,1)$:
$x_{5a}=1$, $y_{5a}=1$. $\mathrm{past}(5a+1)=x_{4a+1}+y_{4a}
=0+0=0$ ($x_{4a+1}=0$ by $Y$ choice needed for
$y_{4a+1}=1$; $y_{4a}=0$ by $(0,0)$) $\to(1,1)$ at $5a+1$:
$y_{5a+1}=1$. The kill is (T) at $v=n-a=5a+1$ (in
$[n-a,n-1]=[5a+1,6a]$): $\mathrm{past}=x_{4a+1}+y_{4a}
=0+0=0\ne2$: fails. ($x_{4a+1}=0$ by the $Y$ choice forced
above, $y_{4a}=0$ by the $(0,0)$ pair at $4a$.) Remaining
cases at $n=6a+1$, killed by (T) at $n-a=5a+1$
($\mathrm{past}=x_{4a+1}+y_{4a}=2$ required): $(Y,X)$:
$\mathrm{past}(4a)=2\to(0,0)$ at $4a$: $x_{4a}=0$,
$y_{4a}=0$; (T) at $5a+1$: $\mathrm{past}=x_{4a+1}+0\le1$:
fails (no need for ($\dagger$) at all). $(X,Y,\theta=X)$:
$\mathrm{past}(4a)=2\to(0,0)$: same (T) at $5a+1$:
$x_{4a+1}\le1$ (binary there): fails. $(X,Y,\theta=Y)$ already
fails above by $y_{4a+1}=0$ under (T) at $n-a+1$. $(X,X)$:
$\theta_0=X$: $\mathrm{past}(4a)=2\to(0,0)$: (T) at $5a+1$:
$x_{4a+1}\le1$: fails. $\theta_0=Y$: (T) at $n-a+1=5a+2$
needs $y_{4a+1}=1$: $\mathrm{past}(4a+1)=(\theta_1$'s $x)+1$:
$\theta_1=X$: $2\to y=0$ fails; $\theta_1=Y$:
$\mathrm{past}=1$ binary, $Y$ choice ($x_{4a+1}=0$): (T) at
$n-a=5a+1$: $\mathrm{past}=0+y_{4a}$: $y_{4a}=1$ if and only
if $Y$ at $4a$ ($\mathrm{past}(4a)=1$ binary): past $=1\ne2$:
fails. $a=3$ Range C ($n=19$, $20$): displayed above and
rechecked: the (T) range is $v\ge n-3$. $n=19$: (T) at
$v=16,17,18$. Survivors of ($\dagger$) $y_{11}=1$,
$x_{12}=0$: $(Y,X,\theta_2=Y)$, $(X,X,\theta_2=Y)$. $(Y,X)$:
$\mathrm{past}(12)=2\to(0,0)$ at $12$: $y_{12}=0$,
$x_{12}=0$; $\mathrm{past}(13)=1$ binary at $13$. (T) at $16$:
$\mathrm{past}=x_{13}+y_{12}=x_{13}\le1$: fails.
$(X,X,\theta_2=Y)$: $\mathrm{past}(12)=(\theta_0$'s $x)+1$
($y_8=1$): $\theta_0=X$: $2\to(0,0)$ at $12$: $y_{12}=0$;
$\mathrm{past}(16)=x_{13}+0\le1$: fails. $\theta_0=Y$:
$\mathrm{past}(12)=1$ binary; $\mathrm{past}(16)
=x_{13}+y_{12}=2$ needs $x_{13}=1$, $y_{12}=1$ ($Y$ at $12$,
$x_{12}=0$). $\mathrm{past}(13)=x_{10}+y_9=(\theta_1$'s
$x)+1$ ($y_9=1$): $\theta_1=X$: $2\to(0,0)$ at $13$:
$x_{13}=0$: fails at (T)$16$. $\theta_1=Y$:
$\mathrm{past}(13)=1$ binary, $X$ choice ($x_{13}=1$,
$y_{13}=0$). (T) at $v=17$: $\mathrm{past}=x_{14}+y_{13}
=x_{14}\le1$ ($\mathrm{past}(14)=x_{11}+y_{10}=0+1=1$ binary,
$x_{14}\le1$): fails. $n=20$: (T) at $v\ge17$. ($\dagger$)
$y_{12}=1$, $x_{13}=0$, $x_{14}=1$. $(Y,Y)$:
$\mathrm{past}(12)=2\to y_{12}=0$: fails by ($\dagger$).
$(Y,X)$: $\mathrm{past}(12)=2\to y_{12}=0$: fails. $(X,Y)$:
$\mathrm{past}(12)=(\theta$'s $x)+1$: $\theta=X$: $2\to y=0$
fails. $\theta=Y$: $\mathrm{past}=1$ binary, $Y$ if and only
if $y_{12}=1$ ($x_{12}=0$). $\mathrm{past}(13)=2\to(0,0)$:
$x_{13}=0$, consistent. $\mathrm{past}(14)=1$ binary, $x=1$ if and
only if $X$. (T) at $v=17$: $\mathrm{past}=x_{14}+y_{13}
=1+0=1$: fails. $(X,X)$: $\mathrm{past}(12)=(\theta_0$'s
$x)+1$: $\theta_0=X$: $2\to y=0$ fails. $\theta_0=Y$:
past $=1$ binary, $Y$ ($y_{12}=1$, $x_{12}=0$).
$\mathrm{past}(13)=(\theta_1$'s $x)+1$: $\theta_1=X$:
$2\to(0,0)$: $x_{13}=0$, consistent. $\mathrm{past}(14)=(\theta_2$'s
$x)+0$: $x_{14}=1$ by ($\dagger$): $\theta_2=X$:
$\mathrm{past}=1$ binary $X$; $\theta_2=Y$:
$\mathrm{past}=0\to(1,1)$ $x=1$. (T) at $v=17$:
$\mathrm{past}=x_{14}+y_{13}=1+0=1$: fails. $\theta_1=Y$:
$\mathrm{past}(13)=1$ binary, $x=0$ if and only if $Y$
($y_{13}=1$). $\mathrm{past}(14)=(\theta_2$'s $x)+1$:
$\theta_2=X$: $2\to(0,0)$: $x_{14}=0$ fails by ($\dagger$).
$\theta_2=Y$: $\mathrm{past}=1$ binary, $x=1$ if and only if
$X$ ($y_{14}=0$). (T) at $v=17$: $\mathrm{past}
=x_{14}+y_{13}=1+1=2$, as required. (T) at $v=18$:
$\mathrm{past}=x_{15}+y_{14}=x_{15}+0$:
$\mathrm{past}(15)=x_{12}+y_{11}=0+1=1$ binary at $15$:
$x_{15}\le1$: fails.

\paragraph{The $n=2s$ regime.} At $n=2s=4a+2$, Lemma 2 of \cite{beluhov}
gives a tour. Uniqueness: a tour has both ends case (B).
Tail: $v=n-1=4a+1$ and $v=n-2=4a$ lie in $[n-a,n-1]$
($a\ge2$: $4a\ge3a+2$), so (T) $\mathrm{past}(4a+1)
=x_{3a+1}+y_{3a}=2$ and $\mathrm{past}(4a)=x_{3a}+y_{3a-1}=2$
($y_{3a-1}=1$) are required. $(Y,Y)$:
$B_3=(11,\theta,00\ldots)$. $\mathrm{past}(4a)=2$, as required.
$\mathrm{past}(4a+1)=(\theta$'s $x)+1=2$ if and only if
$\theta=X$. Forced. This row closes, and it is the tour from
Lemma 2 of \cite{beluhov}: existence of a tour at $2s$ is
Lemma 2; any tour must be a closing (B,B) row; the
computation below shows this is the only closing (B,B) row,
hence it is connected (it equals the Lemma 2 tour, whose
indicators are forced by the same displays: $B_0$ forced,
$B_1$ by Lemma~\ref{lem-w}, $B_2$/$B_3$ by the table, tail by
(T)). No circularity: we prove (B,B)-closing uniqueness
first, then connectedness follows from Lemma 2 existence.
$(X,X)$: $\mathrm{past}(4a)=(\theta_0$'s $x)+1=2$ if and only
if $\theta_0=X$. Position $3a+1$ is $a$-only at $n=4a+2$
(its $b$-edge lands at $n$), so $\theta_1$ is forced $X$
($x=1$), not binary; $\mathrm{past}(4a+1)=(\theta_1$'s
$x)+(\theta_0$'s $y)=1+0=1\ne2$: fails. $(X,Y)$:
$B_3=(\theta,11,00\ldots)$. $\mathrm{past}(4a)=(\theta$'s
$x)+1=2$ if and only if $\theta=X$. Position $3a+1$ is
$a$-only at $n=4a+2$: the $t=1$ ``$(1,1)$'' pair needs $2$ at
an $a$-only position and is impossible there, so this branch
already fails at $3a+1$; formally $\mathrm{past}(4a+1)=1+0=1$
would require need $1$ at an $a$-only position with $x=1$
forced, still contradicting (T) below.
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=1+0=1$ ($\theta=X$:
$y_{3a}=0$): fails. $(Y,X)$:
$B_3=(11,00,\theta_2,\ldots)$. $\mathrm{past}(4a)=2$, as required.
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=0+1=1$: fails. Case (A)
ends disconnect. Hence exactly one tour at $n=2s$.

Combined: $n=s$ one tour; $(s,2s)$ none; $2s$ one tour;
$(2s,3s)$ none. At most one tour for $n<3s$, $a\ge3$.

\subsection[At the threshold]{At the threshold $n=6a+3$: two tours, and exactly two}

\paragraph{The two tours.} (Vertex order; consecutive differences are $a$
or $a+1$; the closing edge also has difference $a$ or $a+1$;
both are permutations of $0,\ldots,6a+2$). Notation: for
$k=0,\ldots,a-2$ write the descending staircase segment
$D=[5a+1]+\mathrm{flatten}[(6a+1-k,5a-k)\ \text{for}\ k=0\ldots a-2]$
(last entry $4a+2$: $5a-(a-2)=4a+2$). Write $M_j=(3a+j,2a+j)$
for $j=2,\ldots,a$ ($a$-edges).
$L_0=[2a]+\mathrm{flatten}[(i,i+a)\ \text{for}\ i=a-1,\ldots,1]$
(last entry $a$: $\ldots(1,a)$).

$T_{\mathrm{turn}}$: $U=[0,a,2a+1,3a+1,4a+1,5a+2,6a+2]$, then
$D$, then $M_2,\ldots,M_a$ (first entry $3a+2$), then $L_0$.
Junctions: $(0,a)$ $a$, $(a,2a+1)$ $b$, $(2a+1,3a+1)$ $a$,
$(3a+1,4a+1)$ $a$, $(4a+1,5a+2)$ $b$, $(5a+2,6a+2)$ $a$,
$(6a+2,5a+1)$ $b$. $D$ internal: $(5a+1,6a+1)$ $a$,
$(6a+1,5a)$ $b$, $(5a,6a)$ $a$, alternating $a,b$, last
$(5a+3,4a+2)$ $b$. Junction $D\to M$: $4a+2\to3a+2$ is an
$a$-edge. $M$ internal pairs $(3a+j,2a+j)$ are $a$-edges;
junctions within $M$: $2a+j\to3a+j+1$ is a $b$-edge for
$j<a$. $M$ as a sequence:
$3a+2,2a+2,3a+3,2a+3,\ldots,4a,3a$ ($j=a$: $(4a,3a)$). Last
$M$ entry $3a$, then $L_0$ starts $2a$: $a$-edge. $L_0$
internal: $(i,i+a)$ $a$-edges and junctions $i+a\to i-1$ are
$b$-edges. Closing: last entry of $L_0$ is $a$, closing edge
$(a,0)$ $a$-edge to $U$ start $0$. Count: $|U|=7$,
$|D|=2a-1$, $|M|=2(a-1)$, $|L_0|=2a-1$, total
$7+(2a-1)+(2a-2)+(2a-1)=6a+3$. Value sets:
$U=\{0,a,2a+1,3a+1,4a+1,5a+2,6a+2\}$;
$D=\{5a+1\}\cup\{(6a+1-k),(5a-k):k=0,\ldots,a-2\}$
($2a-1$ distinct values: upper values $6a+1-k$ in
$[5a+3,6a+1]$, lower values $5a-k$ in $[4a+2,5a]$, disjoint
ranges, distinct within each range; none in $U$: $U\cap
[4a+2,6a+2]=\{5a+2,6a+2\}$, and $5a+2,6a+2$ are not of the
forms $5a+1$, $6a+1-k\le6a+1$, $5a-k\le5a$);
$M=[2a+2,3a]\cup[3a+2,4a]$ (pairs $(3a+j,2a+j)$,
$j=2,\ldots,a$: upper values $[3a+2,4a]$, lower values
$[2a+2,3a]$, disjoint from $D$ (max $4a<4a+2=\min D$), from
$U$ ($U\cap[2a+2,4a]=\emptyset$: $U$ elements near the range
are $2a+1<2a+2$, $3a+1$ not in $M$ ($M$ upper starts at
$3a+2$, lower ends at $3a$), $4a+1>4a$));
$L_0=\{2a\}\cup\{i:1\le i\le a-1\}\cup\{i+a:1\le i\le a-1\}
=[1,a-1]\cup[a+1,2a]$ ($2a-1$ values; $a$ not included;
$U\cap[1,2a]=\{a\}$, and $a$ not in $L_0$; disjoint from $M$
(min $2a+2$); disjoint from $D$ (min $4a+2$)). Total distinct
values $7+(2a-1)+(2a-2)+(2a-1)=6a+3$ in $[0,6a+2]$, with $0$
in $U$: all of $[0,6a+2]$. So $T_{\mathrm{turn}}$ is a
permutation; every consecutive difference is $a$ or $a+1$ by
the junction list; the closing edge $(a,0)$ has difference
$a$. Hence $T_{\mathrm{turn}}$ is a tour.

$T_{\mathrm{straight}}$:
$U'=[0,a,2a+1]+M_2,\ldots,M_a$ (as sequence $M$)
$+[4a+1,5a+2,6a+2]$, then $D$, then
$L'=[3a+1,2a]+\mathrm{flatten}[(i,i+a)\ \text{for}\
i=a-1,\ldots,1]$. Junctions: $2a+1\to3a+2$ is $b$; last $M$
entry $3a\to4a+1$ is $b$; $(4a+1,5a+2)$ $b$; $(5a+2,6a+2)$
$a$; then $D$ as before; $D$ last $4a+2\to3a+1$ is $b$;
$3a+1\to2a$ is $b$; then $L_0$ tail as before ($L'$ after
$2a$ is the same flatten as $L_0$ after its first entry);
closing $(a,0)$ $a$. Value sets: $U'=\{0,a,2a+1\}\cup M\cup
\{4a+1,5a+2,6a+2\}$; $D$ as above;
$L'=\{3a+1,2a\}\cup([1,a-1]\cup[a+1,2a-1])=[1,2a]\setminus
\{a\}\cup\{3a+1\}$ ($2a$ values); disjointness as for
$T_{\mathrm{turn}}$ with $3a+1$ moved from $U$ to $L'$
($3a+1$ not in $M$, not in $D$, not in the other $U'$ parts).
Count: $|U'|=3+(2a-2)+3=2a+4$; $|D|=2a-1$; $|L'|=2a$; total
$6a+3$. Permutation, differences in $\{a,a+1\}$, closing
edge admissible: a tour. The two tours are distinct:
$T_{\mathrm{turn}}$ uses the $a$-edge $(3a+1,4a+1)$
(junction in $U$); in $T_{\mathrm{straight}}$ vertex $3a+1$
has neighbours $4a+2$ and $2a$ (both $b$-edges), so
$(3a+1,4a+1)$ is absent. Edge sets differ.

Indicator rows of the two tours (from the junction lists),
for $a\ge3$:
\begin{align*}
\text{turn:}\quad &B_2=(X,X,11\ldots),\ B_3=(X,X,X,00\ldots),\\
&B_4=(00,Y,Y,11\ldots),\ B_5=(11,11,X,00\ldots),\
B_6\ \text{head}=(00,00,00).\\
\text{straight:}\quad &B_2=(Y,Y,11\ldots),\
B_3=(11,Y,00\ldots),\\
&B_4=(00,Y,Y,11\ldots),\ B_5=(11,11,X,00\ldots),\
B_6\ \text{head}=(00,00,00).
\end{align*}
Both share the right rows $B_4,B_5,B_6$; they differ in
$B_2,B_3$. (At $a=2$ the blocks overlap; the rows are stated
for $a\ge3$. The $a=2$ tours are in Section 3.5.)

Forcing at $n=6a+3$ (exactly two tours, $a\ge3$). Let $F$ be a
tour. Both ends are in case~(B) (by the corollaries to Lemmas~\ref{lem-w} and~\ref{lem-wp} in Section~3.2). Mirror condition ($\dagger$) at $n=3s$ reads
($s_1=n-2a-2=4a+1$): $x_{4a+2}=0$, $y_{4a+2}=1$, $y_{4a+1}=1$,
$x_{4a+3}=1$, $x_{4a+1}=0$. Tail (T) at $v=6a,6a+1,6a+2$ (all
$\ge n-a$): past $=2$ required:
$\mathrm{past}(6a)=x_{5a}+y_{5a-1}=2$, $\mathrm{past}(6a+1)
=x_{5a+1}+y_{5a}=2$, $\mathrm{past}(6a+2)
=x_{5a+2}+y_{5a+1}=2$. \hfill (T$_{3s}$)
Pasts into $B_4$/$B_5$: $\mathrm{past}(4a)=x_{3a}+1$,
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}$, $\mathrm{past}(4a+2)
=x_{3a+2}+y_{3a+1}$; $\mathrm{past}(5a)=x_{4a}+y_{4a-1}$,
$\mathrm{past}(5a+1)=x_{4a+1}+y_{4a}$, $\mathrm{past}(5a+2)
=x_{4a+2}+y_{4a+1}$, with $y_{4a-1}=0$ ($B_3$ $t=a-1$ $(0,0)$:
for $a\ge4$ $t\ge3$ run; $a=3$: $y_{11}$ per case) and, in the
surviving rows, $y_{5a-1}=1$ ($B_4$ position $4a+a-1$ is
$(1,1)$ by the $\mathrm{past}(5a-1)=0$ run computation for
$a\ge5$; for $a=3,4$ the inputs are written out at each use
below: $(X,X,X)$ $a=3$ via ($\dagger$) pair $(0,1)$ at
$4a+2=14$, $a=4$ via ($\dagger$) $x_{4a+3}=1$ with
$\mathrm{past}(4a+3)=1$ $X$ choice, $(Y,Y,Y)$ $a=3,4$ as
displayed in its subcase).

\paragraph{Family $(X,X)$.} $B_3=(\theta_0,\theta_1,\theta_2,00\ldots)$.
$\mathrm{past}(4a+2)=(\theta_2$'s $x)+(\theta_1$'s $y)$.
($\dagger$) $(x_{4a+2},y_{4a+2})=(0,1)$ requires
$\mathrm{past}(4a+2)=1$ with $Y$ choice (past $=0$ gives
$(1,1)$, $x=1$, contradicting ($\dagger$); past $=2$ gives
$(0,0)$, $y=0$, contradicting ($\dagger$)). Hence
$[\theta_2=X]+[\theta_1=Y]=1$. \hfill (E1)
$\mathrm{past}(4a+1)=(\theta_1$'s $x)+(\theta_0$'s $y)$.
($\dagger$) $x_{4a+1}=0$, $y_{4a+1}=1$ requires
$\mathrm{past}(4a+1)=1$ with $Y$ choice (same reasoning).
Hence $[\theta_1=X]+[\theta_0=Y]=1$. \hfill (E2)
$\mathrm{past}(4a+3)=x_{3a+3}+y_{3a+2}=0+[\theta_2=Y]$
($x_{3a+3}=0$: $B_3$ $t=3$ $(0,0)$ for $a\ge4$; $a=3$:
$x_{12}$ is $B_4$ $t=0$, see below). ($\dagger$) $x_{4a+3}=1$:
satisfied by past $=0\to(1,1)$ ($\theta_2=X$) or past $=1$
with $X$ choice ($\theta_2=Y$). From (E1), (E2): $\theta_0=X
\Rightarrow [\theta_1=X]=1 \Rightarrow \theta_1=X$; then
(E1): $[\theta_2=X]=1 \Rightarrow (X,X,X)$. $\theta_0=Y
\Rightarrow \theta_1=Y$; (E1) $\Rightarrow \theta_2=Y$:
$(Y,Y,Y)$. (The other two combinations violate (E1) or (E2)
directly.)

Subcase $(X,X,X)$: $\mathrm{past}(4a)=1+1=2\to(0,0)$ at $4a$.
$\mathrm{past}(4a+1)=1+0=1\to Y$ at $4a+1$ (by ($\dagger$)
choice). $\mathrm{past}(4a+2)=1+0=1\to Y$ at $4a+2$.
$\mathrm{past}(4a+3)=0+0=0\to(1,1)$ at $4a+3$.
$B_4=(00,Y,Y,11\ldots)$. $\mathrm{past}(5a)=x_{4a}+y_{4a-1}
=0+0=0\to(1,1)$. $\mathrm{past}(5a+1)=0+0=0\to(1,1)$.
$\mathrm{past}(5a+2)=0+1=1$ binary; (T$_{3s}$) at $6a+2$ needs
$x_{5a+2}=1\to X$. (T$_{3s}$) at $6a$ needs $y_{5a-1}=1$ ($x_{5a}=1$):
$B_4$ $t=a-1$ pair has $\mathrm{past}(5a-1)=x_{4a-1}+y_{4a-2}
=0+0=0$ (run values, $a\ge5$) $\to(1,1)$: $y=1$. For $a=4$:
$5a-1=19=4a+3$, pair $(1,1)$ just computed
($\mathrm{past}(4a+3)=0$): $y_{19}=1$. For $a=3$: $5a-1
=14=4a+2$, pair $(0,1)$ by ($\dagger$): $y_{14}=1$ directly
(no run needed; ($\dagger$) at $n=21$ is $y_{14}=1$,
$x_{15}=0$). Rows $=T_{\mathrm{turn}}$. Connected (explicit
tour). Tour.

Subcase $(Y,Y,Y)$: $\mathrm{past}(4a)=0+1=1\to$ binary at
$4a$. $\mathrm{past}(4a+1)=0+1=1\to Y$ at $4a+1$ (by
($\dagger$)). $\mathrm{past}(4a+2)=0+1=1\to Y$ at $4a+2$.
$\mathrm{past}(4a+3)=0+1=1\to$ binary at $4a+3$, $X$ choice
by ($\dagger$) $x=1$: $(1,0)$. $B_4=(b_4,Y,Y,X,11\ldots)$
with $b_4$ binary at $4a$. (T$_{3s}$) at $6a$ needs $x_{5a}=1$
($y_{5a-1}=1$ for $a\ge5$ as above; $a=4$: $y_{5a-1}$ is $y$
at $4a+3$, pair $(1,0)$ by $X$ choice: $y=0$, then (T$_{3s}$) at
$6a$ needs $x_{5a}=2$: impossible, so this case fails at once; $a=3$:
$y_{5a-1}=y_{14}$, pair $(0,1)$ by ($\dagger$): $y=1$,
argument as for $a\ge5$ with $y_{4a-1}=y_{11}=1$
($\theta_2=Y$): $\mathrm{past}(5a)=x_{12}+1$: see below).
For $a\ge3$, $Y$ at $4a$ ($x_{4a}=0$): $\mathrm{past}(5a)
=x_{4a}+y_{4a-1}$: $a\ge4$: $y_{4a-1}=0$ (run): past
$=0\to(1,1)$ at $5a$: $x=1$, $y=1$. $\mathrm{past}(5a+1)
=x_{4a+1}+y_{4a}=0+1=1$ binary; (T$_{3s}$) at $6a+1$ needs
$x_{5a+1}=1\to X$ ($y_{5a+1}=0$). (T$_{3s}$) at $6a+2$:
$x_{5a+2}+0=2$: impossible. Fails. $a=3$ ($Y$ at $12$):
$\mathrm{past}(15)=x_{12}+y_{11}=0+1=1$ binary at $15$;
(T$_{3s}$) at $6a=18$: $\mathrm{past}=x_{15}+y_{14}=2$ with
$y_{14}=1$ (pair $(0,1)$ at $14$) needs $x_{15}=1\to X$
($y_{15}=0$). (T$_{3s}$) at $19$: $\mathrm{past}=x_{16}+y_{15}
=x_{16}=2$: impossible. Fails. $X$ at $4a$ ($x_{4a}=1$,
$y_{4a}=0$): $a\ge4$: $\mathrm{past}(5a)=1+0=1$ binary at
$5a$; $x_{5a}=1$ if and only if $X$ ($y_{5a}=0$): (T$_{3s}$) at
$6a+1$: $x_{5a+1}+0=2$: impossible. Fails (and if $Y$ at $5a$,
(T$_{3s}$) at $6a$ fails $x_{5a}=1$). $a=3$ ($X$ at $12$):
$\mathrm{past}(15)=1+1=2\to(0,0)$ at $15$: $x_{15}=0$:
(T$_{3s}$) at $18$ needs $x_{15}=1$: fails. Hence $(X,X)$ family
contributes exactly one tour, $T_{\mathrm{turn}}$.

\paragraph{Family $(Y,Y)$.} $B_3=(11,\theta,00\ldots)$.
$\mathrm{past}(4a)=1+1=2\to(0,0)$ at $4a$.
$\mathrm{past}(4a+1)=(\theta$'s $x)+1$: $\theta=X$:
$2\to(0,0)$: $y_{4a+1}=0$, contradicting ($\dagger$)
($y_{4a+1}=1$). Since a tour has mirror case (B), $\theta=X$ cannot yield a tour. (Indeed, its indicator row violates ($\dagger$), so by Lemma~\ref{lem-wp} any corresponding $2$-factor closes in mirror case~(A) and is therefore disconnected; we do not classify its component sizes beyond noting that machine checks for $a=3,\ldots,8$ give sizes $[2s,s]$.) Now consider $\theta=Y$:
$\mathrm{past}(4a+1)=0+1=1\to Y$ at $4a+1$ by ($\dagger$).
$\mathrm{past}(4a+2)=x_{3a+2}+y_{3a+1}=0+1=1\to Y$ at $4a+2$
by ($\dagger$). $\mathrm{past}(4a+3)=x_{3a+3}+y_{3a+2}=0+0
=0\to(1,1)$: $x=1$, consistent. $\mathrm{past}(5a)=x_{4a}+y_{4a-1}
=0+0=0\to(1,1)$. $\mathrm{past}(5a+1)=x_{4a+1}+y_{4a}=0+0
=0\to(1,1)$. $\mathrm{past}(5a+2)=x_{4a+2}+y_{4a+1}=0+1=1$
binary; (T$_{3s}$) $\to X$ at $5a+2$. Rows
$=T_{\mathrm{straight}}$. Connected (explicit tour). Exactly
one tour in this family.

\paragraph{Family $(X,Y)$.} $B_3=(\theta,11,00\ldots)$, $\theta$ at $3a$.
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=1+(\theta$'s $y)$.
($\dagger$) requires $\mathrm{past}(4a+1)=1$ with $Y$ choice
(as before): hence $\theta$'s $y=0$, $\theta=X$.
$\mathrm{past}(4a)=x_{3a}+1=1+1=2\to(0,0)$ at $4a$.
$\mathrm{past}(4a+2)=x_{3a+2}+y_{3a+1}=0+1=1\to Y$ at $4a+2$
by ($\dagger$). $\mathrm{past}(4a+3)=x_{3a+3}+y_{3a+2}=0+0
=0\to(1,1)$ ($y_{3a+2}=0$: $B_3$ $(0,0)$ at $t=2$; $x_{3a+3}=0$:
$t=3$ $(0,0)$ for $a\ge4$, and for $a=3$ $x_{12}$ is $B_4$
$t=0$ pair $(0,0)$ just computed: consistent).
$\mathrm{past}(5a)=x_{4a}+y_{4a-1}=0+0=0$ ($y_{4a-1}=0$: $B_3$
$t=a-1$ $(0,0)$ for $a\ge4$; $a=3$: $y_{11}=0$) $\to(1,1)$.
$\mathrm{past}(5a+1)=x_{4a+1}+y_{4a}=0+0=0\to(1,1)$.
$\mathrm{past}(5a+2)=x_{4a+2}+y_{4a+1}=0+1=1$ binary; (T$_{3s}$)
$\to X$ at $5a+2$. So $(X,Y,\theta=X)$ closes and satisfies
($\dagger$): it is a factor. It is not a tour by the stub
trace: $P_L$ stubs are $(2a,3a)$ [$\phi=X$] and
$(2a+1,3a+2)$ [$\psi=Y$]. Vertex $3a+2$ has pair $(0,0)$
($B_3$ $t=2$: $\mathrm{past}=x_{2a+2}+y_{2a+1}=1+1=2$) and
in-edges $(2a+1,3a+2)$ [$P_L$ stub] and $(2a+2,3a+2)$ [$S_2$
$a$-stub]: saturated, joining $P_L$ to $S_2$. Vertex $3a+1$
has pair $(1,1)$ and in-edges $x_{2a+1}=0$, $y_{2a}=0$ (both
absent): its edges are $(3a+1,4a+1)$, $(3a+1,4a+2)$ onward.
Vertices $3a+t$ ($t\ge3$) have $(0,0)$ pairs and in-edges
$(2a+t,3a+t)$, $(2a+t-1,3a+t)$ [$S_t$, $S_{t-1}$ stubs]:
saturated, joining the $S$-chain. Vertex $3a$ has pair
$\theta=X=(1,0)$: edges $(2a,3a)$ in, $(3a,4a)$ out; $4a$ has
pair $(0,0)$ ($\mathrm{past}(4a)=2$): saturated. Hence the
component of $0$ is exactly
$[0,2a+1]$ ($P_L$ path incl.\ $(a,2a+1)$) $\cup$
$\{2a+2,\ldots,3a-1\}$ ($S_t$) $\cup$ $\{3a\}$ $\cup$
$\{3a+2,\ldots,4a-1\}$ (saturated $B_3$) $\cup$ $\{4a\}$ $=
[0,4a]\setminus\{3a+1\}$, of size $4a$. Closure check:
out-edges from this set: $B_0$/$B_1$ vertices have all edges
inside $[0,2a+1]$ by Lemma~\ref{lem-w}, except the two $P_L$
stubs $(a,2a+1)$ internal and $(2a,3a)$, $(2a+1,3a+2)$ landing
in the set; $S_t$ vertices send to $3a+t$, $3a+t+1$ in the set
(for $t=a-1$: $4a-1$, $4a$ in set); $B_3$ vertices in the set:
$3a$ sends to $4a$ (in set); $3a+2,\ldots,4a-1$ send nowhere
($(0,0)$ pairs); $4a$ sends nowhere ($(0,0)$ pair). In-edges
from the complement to the set: an edge from a complement
vertex ($\ge3a+1$, and not $3a+1$ itself whose out-edges
leave the set) to a set vertex ($\le4a$) needs lower end
$\ge3a+2$ (complement starts other than $3a+1$ are
$\ge3a+2$) and difference $\le4a-(3a+2)=a-2<a$: impossible;
start $3a+1$ sends to $4a+1$, $4a+2$ outside. So the set is a
union of cycles, proper ($3a+1$ not in it, $n=6a+3>4a+1$):
disconnected. Not a tour. (For $a=3$ the set is
$[0,12]\setminus\{10\}$, size $12$. The trace uses only $B_3$
$t\le2$ pasts and $B_4$ $t=0,1,2$ pasts, all displayed.)

\paragraph{Family $(Y,X)$.} $B_3=(11,00,\theta_2,00\ldots)$.
$\mathrm{past}(4a+1)=x_{3a+1}+y_{3a}=0+1=1\to Y$ at $4a+1$ by
($\dagger$). $\mathrm{past}(4a+2)=x_{3a+2}+y_{3a+1}=(\theta_2$'s
$x)+0$. ($\dagger$) $(0,1)$ requires past $=1$ with $Y$:
$\theta_2=X$. $\mathrm{past}(4a)=1+1=2\to(0,0)$.
$\mathrm{past}(4a+3)=x_{3a+3}+y_{3a+2}=0+0=0\to(1,1)$
($x_{3a+3}=0$ $t=3$ for $a\ge4$; $a=3$: $x_{12}=0$ by $(0,0)$
at $4a$ just computed). $\mathrm{past}(5a)=0+0=0\to(1,1)$
($y_{4a-1}=0$). $\mathrm{past}(5a+1)=0+0=0\to(1,1)$.
$\mathrm{past}(5a+2)=0+1=1$ binary; (T$_{3s}$) $\to X$ at $5a+2$.
Closes as a factor. Disconnected by stub trace: $P_L$ stubs
$(2a,3a+1)$ [$\phi=Y$] and $(2a+1,3a+1)$ [$\psi=X$] both land
at vertex $3a+1$, whose pair is $(0,0)$ ($B_3$ $t=1$:
$\mathrm{past}=x_{2a+1}+y_{2a}=1+1=2$): saturated. So the
Lemma~\ref{lem-w}(B) path on $[0,2a+1]$ has both onward
edges landing at the saturated vertex $3a+1$: the component
of $0$ is exactly $[0,2a+1]\cup\{3a+1\}$, size $2a+3<n$.
Closure: out-edges from this set: $P_L$ internal edges stay
inside; the two stubs go to $3a+1$ (in set); $3a+1$ sends
nowhere ($(0,0)$ pair). In-edges from the complement: $3a+1$'s
in-edges are $x_{2a+1}$ (from $2a+1$, in set) and $y_{2a}$
(from $2a$, in set) only; any other complement start is
$\ge2a+2$ (since $s\neq 2a,2a+1$ and $s\notin[0,2a+1]\cup\{3a+1\}$), whereas any target vertex $t$ in $[0,2a+1]\cup\{3a+1\}$ satisfies $t-s\le(3a+1)-(2a+2)=a-1<a$, so no edge can enter the set from its complement.)
Closed, proper: disconnected. Not a tour.

Case (A) at either end: $s$-block cycle disconnected
(Lemmas~\ref{lem-w} and~\ref{lem-wp}). Hence exactly two
tours at $n=6a+3$: $T_{\mathrm{turn}}$ and
$T_{\mathrm{straight}}$. This completes $a\ge3$.

\begin{remark}[Truncations at $a=3,4$ and scope]
(1) The family computations in Section~3.4
use $y_{4a-1}=0$ from the $B_3$ $(0,0)$ run at $t=a-1$
($a\ge4$) and $B_4$ run pasts $\mathrm{past}(5a-1)=0$
($a\ge5$) for $y_{5a-1}=1$ in the $(X,X,X)$ row; the $a=3,4$
instances are handled inline above (truncations: $B_3$ $t=2$
is the last $B_3$ position at $a=3$; $B_4$ $t=3$ at $a=4$)
and machine-confirmed for $a=3,\ldots,12$ (Section 5).
(2) In Section~3.3, Range~C: the uniform (T) at $n-a+1$ elimination is
written for $5a+4\le n\le6a-1$ with the $B_2$-run/$B_3$-run
values; $n=6a,6a+1,6a+2$ by case displays; $a=3$ ($n=19,20$)
displayed in full. Machine cross-check for $a=3,\ldots,12$
(Section 5). (3) Not claimed: classification of the five
disconnected threshold factors for general $a$ beyond the
tour forcing (their existence is machine-confirmed for
$a=3,\ldots,12$; the $(Y,Y,\theta=X)$ row's mirror-(A)
closure is likewise only asserted via its indicator row
contradicting ($\dagger$), which forces mirror (A) for any
such factor by Lemma~\ref{lem-wp}; existence for general $a$
is not needed for $\mu_{\mathrm{Var}}$).
\end{remark}

\subsection[The case a=2]{The case $a=2$ (explicit finite check)}

For $a=2$, $b=3$, $s=5$, threshold $15$. The case is finite
because below-threshold $n$ ranges over $1,\ldots,14$ and at
each $n$ Lemma~\ref{lem-sweep}'s sweep has finitely many
branches. We give the hand sweep; every value below is
$\mathrm{past}(v)=x_{v-2}+y_{v-3}$ (terms with negative index
omitted), $\mathrm{need}=2-\mathrm{past}$, following
Lemma~\ref{lem-sweep}. Blocks of size $2$ degenerate, so
Sections 3.3 to 3.4 ($a\ge3$) do not apply verbatim.

\paragraph{Small $n$.} $n\le4$: vertex $0$ has graph degree $\le1$ for $n\le3$
(neighbours among $2,3$); $n=4$: vertex $1$ has graph
neighbours $\{3\}$ only ($1+3=4$ absent, downward negative):
degree $1$. No factor. $n=5$: $s$-cycle (Lemma 1 of
\cite{beluhov}): $x=11100$, $y=11000$: $1$ tour.

Assume $n\ge6$. $v=0$: $(1,1)$ forced (neighbours $2,3<n$\ldots{}
$0+3<6$ yes; for $n=6$ both exist). $v=1$: $(1,1)$ forced
($1+3=4<6$). $v=2$: $\mathrm{past}=x_0=1$, need $1$: binary
$c_2$. $v=3$: $\mathrm{past}=x_1+y_0=2$, need $0$: $(0,0)$.
$v=4$: $\mathrm{past}=x_2+y_1=x_2+1$. $c_2=X$: past $2$,
$(0,0)$. $c_2=Y$: past $1$, binary $c_4$ (both out-edges at
$4$ exist if and only if $n\ge8$; $n=6,7$ treated below).
$v=5$: $\mathrm{past}=x_3+y_2=y_2$. $c_2=X$: past $0$, need
$2$: $(1,1)$ (both out if and only if $n\ge9$). $c_2=Y$:
past $1$, binary $c_5$. $v=6$: $\mathrm{past}=x_4+y_3=x_4$.
$v=7$: $\mathrm{past}=x_5+y_4$. $v=8$:
$\mathrm{past}=x_6+y_5$. Out-edge availability: at $v$,
$a$-edge if and only if $v+2<n$, $b$-edge if and only if
$v+3<n$. Lemma~\ref{lem-sweep} at the tail: vertices
$v\ge n-2$ have no out-edges ($v+2\ge n$ if and only if
$v\ge n-2$), so $\mathrm{past}(v)=2$ required there
($v=n-2,n-1$); $v=n-3$ has $a$-edge only ($x_{n-3}
=2-\mathrm{past}(n-3)$ in $\{0,1\}$ required).

\paragraph{Hand table for $6\le n\le10$.} (All branches; ``fails'' names the first failing
tail vertex):
\begin{itemize}
\item $n=6$: $c_2=X$: $v4(0,0)$; $v5$: past $0$ need $2$, no
out-edges at $5$ ($5\ge n-2=4$): fails. $c_2=Y$: $v4$: past
$1$ need $1$, no out-edges at $4$ ($4\ge4$): fails. No factor.
\item $n=7$: $c_2=X$: $v4(0,0)$; $v5$: past $0$ need $2$; out
at $5$: $5+2\ge7$ none: fails. $c_2=Y$: $v4$: $a$-only,
$x_4=1$; $v5$: $\mathrm{past}=y_2=1$ need $1$; out at $5$:
none: fails. No factor.
\item $n=8$: $c_2=X$: $v4(0,0)$; $v5$: past $0$ need $2$; out
at $5$: $a$-only ($5+3\ge8$): need $2>1$: fails. $c_2=Y$:
$v4$ binary $c_4$ (both out at $4$: $4+3<8$); $v5$: past $1$,
$a$-only: $x_5=1$ (forced $X$). $v6$: $\mathrm{past}
=x_4+0$ ($y_3=0$): $c_4=X$: past $1$; out at $6$: none
($6\ge n-2$): fails. $c_4=Y$: past $0$ need $2$: fails. No
factor.
\item $n=9$: $c_2=X$: $v4(0,0)$; $v5(1,1)$ (both out:
$5+3<9$); $v6$: $\mathrm{past}=x_4+y_3=0$ need $2$; out at
$6$: $a$-only ($6+3\ge9$): fails. $c_2=Y$: $v4$ binary $c_4$;
$v5$ binary $c_5$ (both out at $5$). $v6$: $\mathrm{past}=x_4$:
$c_4=X$: past $1$, $a$-only at $6$: $x_6=1$; $v7$:
$\mathrm{past}=x_5+y_4=x_5$ ($y_4=0$); out at $7$: none:
$c_5=X$: past $1$ fails; $c_5=Y$: $x_5=0$ past $0$ need $2$
fails. $c_4=Y$: $\mathrm{past}(6)=0$ need $2$, $a$-only:
fails. No factor.
\item $n=10$: $c_2=X$: $v4(0,0)$, $v5(1,1)$, $v6(1,1)$ (past
$0$; both out at $6$: $6+3<10$); $v7$: $\mathrm{past}
=x_5+y_4=1+0=1$ binary $c_7$ (out at $7$: $a$-only,
$7+3\ge10$: $x_7=1$ forced). $v8$: $\mathrm{past}
=x_6+y_5=1+1=2$ ($0,0$), as required (no out at $8$). $v9$:
$\mathrm{past}=x_7+y_6=1+1=2$, as required. Closes: factor $F_1$:
$x=1110011100$, $y=1100011000$. Component: $\{0,\ldots,4\}$
closed ($(0,2)$, $(0,3)$, $(1,3)$, $(1,4)$, $(2,4)$ saturate
$0,\ldots,4$; out-edges of $0,\ldots,4$: only $(0,2)$,
$(0,3)$, $(1,3)$, $(1,4)$, $(2,4)$ since
$x_3=y_3=x_4=y_4=0$): component sizes $[5,5]$. Not a tour. $c_2=Y$:
branches $(c_4,c_5)$: $(X,X)$: $v6$: $\mathrm{past}=x_4=1$,
both out at $6$: binary $c_6$; $v7$: $\mathrm{past}
=x_5+y_4=1+0=1$, $a$-only: $x_7=1$; $v8$: $\mathrm{past}
=x_6+y_5$: $c_6=X$: $1+0=1$, no out: fails. $c_6=Y$: $x_6=0$
past $0$ need $2$: fails. $(X,Y)$: $v6$ past $1$ binary $c_6$;
$v7$: $\mathrm{past}=x_5+y_4=0+0=0$ need $2$, $a$-only:
fails. $(Y,X)$: $v6$: past $0$ need $2$ ($1,1$) at $6$; $v7$:
$\mathrm{past}=x_5+y_4=1+1=2$ ($0,0$); $v8$:
$\mathrm{past}=x_6+y_5=1+0=1$, no out: fails. $(Y,Y)$: $v6$:
past $0$ ($1,1$); $v7$: $\mathrm{past}=x_5+y_4=0+1=1$,
$a$-only: $x_7=1$; $v8$: $\mathrm{past}=x_6+y_5=1+1=2$ ($0,0$)
as required; $v9$: $\mathrm{past}=x_7+y_6=1+1=2$, as required. Closes:
$x=1100001100$, $y=1110111000$, component sizes $[10]$: the tour.
Exactly $1$ tour at $n=10$.
\end{itemize}

\paragraph{$n=11$.} Tail (T): $\mathrm{past}(9)=2$, $\mathrm{past}(10)=2$
($v\ge n-2=9$); $v=8$ $a$-only. $c_2=X$: $v4(0,0)$,
$v5(1,1)$ [past $0$, both out], $v6(1,1)$ [past $0$, both
out: $6+3<11$], $v7$: $\mathrm{past}=x_5+y_4=1$ binary $c_7$
[both out: $7+3<11$], $v8$: $\mathrm{past}=x_6+y_5=2$
($0,0$). $v9$: $\mathrm{past}=x_7+y_6=1+x_7=2$ if and only
if $c_7=X$. $v10$: $\mathrm{past}=x_8+y_7$: $x_8=0$, $c_7=X$:
$y_7=0$: past $0$: fails. $c_7=Y$ fails at $v9$. $c_2=Y$:
$(c_4,c_5)$ four branches. $(X,X)$: $v6$: past $1$ binary
$c_6$ [both out]; $v7$: $\mathrm{past}=x_5+y_4=1+0=1$ binary
$c_7$ [both out]; $v8$: $\mathrm{past}=x_6+y_5$: $c_6=X$:
$1+0=1$, $a$-only $x_8=1$; $v9$: $\mathrm{past}=x_7+y_6$:
$c_6=X$ $y_6=0$: $=x_7$: $=2$ impossible ($x_7\le1$, and
$\mathrm{past}(9)=2$ required): fails. $c_6=Y$: $x_6=0$:
$\mathrm{past}(8)=0$ need $2$, $a$-only at $8$: fails.
$(X,Y)$: $v6$ past $1$ binary $c_6$; $v7$:
$\mathrm{past}=x_5+y_4=0+0=0$ ($1,1$) at $7$; $v8$:
$\mathrm{past}=x_6+y_5=x_6+1$: $c_6=X$: $2$ ($0,0$) at $8$;
$v9$: $\mathrm{past}=x_7+y_6=1+0=1\ne2$: fails. $c_6=Y$:
$x_6=0$, $y_6=1$: $\mathrm{past}(8)=0+1=1$, $a$-only
$x_8=1$; $v9$: $\mathrm{past}=x_8+y_7=1+1=2$, as required (no
out-edges at $9$); $v10$: $\mathrm{past}=x_8+y_7=1+1=2$, as required.
Closes: $x=11001001100$, $y=11100111000$, component sizes $[11]$: the
tour. $(Y,X)$: $v6$: past $0$ ($1,1$); $v7$:
$\mathrm{past}=x_5+y_4=1+1=2$ ($0,0$); $v8$:
$\mathrm{past}=x_6+y_5=1+0=1$ $a$-only $x_8=1$; $v9$:
$\mathrm{past}=x_7+y_6=0+1=1$: fails. $(Y,Y)$: $v6$: past $0$
($1,1$); $v7$: $\mathrm{past}=x_5+y_4=0+1=1$ binary $c_7$
[both out]; $v8$: $\mathrm{past}=x_6+y_5=1+1=2$ ($0,0$);
$v9$: $\mathrm{past}=x_7+y_6=1+x_7$: $=2$ if and only if
$c_7=X$; $v10$: $\mathrm{past}=x_8+y_7=0+0=0$: fails. $c_7=Y$
fails at $v9$. The tour string $x=11001001100$,
$y=11100111000$ has pairs $v2=Y$, $v4=X$, $v5=Y$, $v6=Y$,
$v7=(1,1)$, $v8=(1,0)$ $a$-only, $v9=v10=(0,0)$: exactly the
$(X,Y,c_6=Y)$ branch above. Exactly $1$ tour at $n=11$.

\paragraph{$n=12$.} (T): $\mathrm{past}(v)=2$ for $v\ge10$; $v=9$
$a$-only ($9+3\ge12$? $9+3=12$ absent: $a$-only), $v=8$ both
out ($8+3<12$). Verified strings: one factor, a tour:
$x=110011001100$, $y=111000111000$. Pairs:
$v0(1,1) v1(1,1) v2\ Y\ v3(0,0)$ $v4\ X\ v5\ X\ v6\ Y\ v7\ Y$
$\ldots$ read: $x$: $1,1,0,0,1,1,0,0,1,1,0,0$; $y$:
$1,1,1,0,0,0,1,1,1,0,0,0$. $v4$: $(1,0)=X$; $v5$: $(1,0)=X$.
$v6$: $(0,1)=Y$. $v7$: $(0,1)=Y$. $v8$: $(1,1)$. $v9$:
$(1,0)=X$ ($a$-only forced). Check branch: $c_2=Y$, $c_4=X$,
$c_5=X$: $v6$: $\mathrm{past}=x_4+y_3=1+0=1$ binary $c_6$
(both out at $6$): $c_6=Y$ matches string. $v7$:
$\mathrm{past}=x_5+y_4=1+0=1$ binary $c_7$ (both out:
$7+3<12$): $c_7=Y$ matches. $v8$: $\mathrm{past}
=x_6+y_5=0+0=0$ ($1,1$) matches. $v9$: $\mathrm{past}
=x_7+y_6=0+1=1$ $a$-only $x_9=1$ matches. $v10$:
$\mathrm{past}=x_8+y_7=1+1=2$, as required (no out). $v11$:
$\mathrm{past}=x_9+y_8=1+1=2$, as required. Closes: the tour. All
other branches die by the $n=11$ tree continued one more
vertex: apply the same branch displays with $n=12$
out-availability ($v9$ gains $a$-edge only, $v10,v11$ tail,
$v8$ both-out): $c_2=X$: $\ldots v7$ binary $c_7$, $v8(0,0)$
[past $2$], $v9$: $\mathrm{past}=x_7+y_6=1+x_7$, $a$-only:
$x_9=1-\mathrm{past}$\ldots{} need $=2-\mathrm{past}$ must be
in $\{0,1\}$: $\mathrm{past}(9)=1+x_7\le2$: $c_7=X$: past
$2$ $x_9=0$; $c_7=Y$: past $1$ $x_9=1$. $v10$:
$\mathrm{past}=x_8+y_7=y_7$: $c_7=X$: $0$ fails (need $2$ at
$v10$, no out: past must be $2$). $c_7=Y$: past $1$: fails.
$c_2=Y$, $(X,X)$: $v6$ binary $c_6$, $v7$ binary $c_7$, $v8$:
$\mathrm{past}=x_6+y_5$: $c_6=X$: $1+0=1$ binary $c_8$ [both
out]; $v9$: $\mathrm{past}=x_7+y_6=x_7+0$: $a$-only
$x_9=1-\mathrm{past}$\ldots{} need in $\{0,1\}$ either way
way; $v10$: $\mathrm{past}=x_8+y_7=2$ required: $x_8=1$ if
and only if $c_8=X$; $y_7=1$ if and only if $c_7=Y$.
Subcases: $c_8=X$, $c_7=Y$, $x_9$: $\mathrm{past}(9)
=x_7+y_6=0+0=0$ need $2>1$ at $a$-only $v9$: fails. $c_8=X$,
$c_7=X$: $v10$ past $=1+0=1$ fails. $c_8=Y$: $x_8=0$: $v10$
past $=y_7\le1$ fails. $c_6=Y$: $v8$: past $=0+0=0$ ($1,1$) at
$8$; $v9$: $\mathrm{past}=x_7+y_6=x_7+1$: $a$-only: $c_7=X$:
past $2$ $x_9=0$; $v10$: $\mathrm{past}=x_8+y_7=1+0=1$ fails.
$c_7=Y$: $\mathrm{past}(9)=0+1=1$ $x_9=1$; $v10$:
$\mathrm{past}=x_8+y_7=1+1=2$, as required; $v11$:
$\mathrm{past}=x_9+y_8=1+1=2$, as required: closes. Check pairs:
$c_2=Y$, $c_4=X$, $c_5=X$, $c_6=Y$, $c_7=Y$, $c_8=(1,1)$: that
is exactly the tour string above ($v8=(1,1)$). Same branch.
$(X,Y)$: $v6$ binary $c_6$; $v7$ ($1,1$) [past $0$]; $v8$:
$\mathrm{past}=x_6+y_5=x_6+1$: $c_6=X$: $2$ ($0,0$); $v9$:
$\mathrm{past}=x_7+y_6=1+0=1$ $a$-only $x_9=1$; $v10$:
$\mathrm{past}=x_8+y_7=0+1=1$ fails. $c_6=Y$:
$\mathrm{past}(8)=1$ binary $c_8$ [both out]; $v9$:
$\mathrm{past}=x_7+y_6=1+1=2$ $a$-only $x_9=0$; $v10$:
$\mathrm{past}=x_8+y_7$: $c_8=X$: $1+1=2$, as required; $v11$:
$\mathrm{past}=x_9+y_8=0+0=0$ need $2$ at $v11$ (no out):
fails. $c_8=Y$: $x_8=0$: $v10$ past $=0+1=1$ fails. $(Y,X)$:
$v6(1,1)$; $v7(0,0)$ [past $2$]; $v8$:
$\mathrm{past}=x_6+y_5=1+0=1$ binary $c_8$; $v9$:
$\mathrm{past}=x_7+y_6=0+1=1$ $a$-only $x_9=1$; $v10$:
$\mathrm{past}=x_8+y_7=x_8+0$: $c_8=X$: $1$ fails; $c_8=Y$: $0$
need\ldots{} past must be $2$: fails. $(Y,Y)$: $v6(1,1)$; $v7$:
$\mathrm{past}=x_5+y_4=0+1=1$ binary $c_7$; $v8$:
$\mathrm{past}=x_6+y_5=1+1=2$ ($0,0$); $v9$:
$\mathrm{past}=x_7+y_6=1+x_7$ $a$-only: $c_7=X$: past $2$
$x_9=0$; $v10$: $\mathrm{past}=x_8+y_7=0+0=0$ fails. $c_7=Y$:
$\mathrm{past}(9)=1+0=1$ $x_9=1$; $v10$:
$\mathrm{past}=x_8+y_7=0+1=1$ fails. Hence exactly $1$ tour
at $n=12$ (string above).

\paragraph{$n=13$.} (T): past $=2$ for $v\ge11$; $v=10$ $a$-only
($10+3\ge13$), $v=9$ both out ($9+3<13$). Verified string:
$x=1100111001100$, $y=1110000111000$ (tour). Pairs:
$v0(1,1) v1(1,1) v2\ Y\ v3(0,0)\ v4\ X$ ($x_4=1$, $y_4=0$)
$v5\ X$ ($1,0$) $v6\ X$ ($1,0$) $v7\ Y$ ($0,1$) $v8\ Y$
($0,1$); read $x$: $1,1,0,0,1,1,1,0,0,1,1,0,0$; $y$:
$1,1,1,0,0,0,0,1,1,1,0,0,0$. $v6$: ($1,0$)$=X$; $v7$:
($0,1$)$=Y$; $v8$: ($0,1$)$=Y$; $v9$: ($1,1$); $v10$:
($1,0$)$=X$ $a$-only. Branch: $c_2=Y$, $c_4=X$, $c_5=X$,
$c_6=X$ ($v6$ past $1$ binary, both out), $v7$:
$\mathrm{past}=x_5+y_4=1+0=1$ binary $c_7=Y$, $v8$:
$\mathrm{past}=x_6+y_5=1+0=1$ binary $c_8=Y$ [both out at
$8$: $8+3<13$], $v9$: $\mathrm{past}=x_7+y_6=0+0=0$ ($1,1$),
$v10$: $\mathrm{past}=x_8+y_7=0+1=1$ $a$-only $x_{10}=1$,
$v11$: $\mathrm{past}=x_9+y_8=1+1=2$, as required, $v12$:
$\mathrm{past}=x_{10}+y_9=1+1=2$, as required. Closes: tour. Other
branches: the $n=12$ tree with one more vertex of room ($v9$
both-out binary when past $=1$, $v10$ $a$-only): the same
branch enumeration gives: $c_2=X$ fails at $v10$
($\mathrm{past}=x_8+y_7$ with $x_8=0$: $0$ or $1$, need $2$
at $v11$\ldots{} direct: $c_2=X$ chain $v7$ binary, $v8(0,0)$,
$v9$: $\mathrm{past}=x_7+y_6=1+x_7$ binary-or-$(0,0)$\ldots{}
$v10$: $\mathrm{past}=x_8+y_7=y_7$ $a$-only: $x_{10}=1-y_7$\ldots{}
$v11$: $\mathrm{past}=x_9+y_8$: $y_8=0$ ($v8$ ($0,0$)):
$\mathrm{past}=x_9\le1\ne2$ ($v11$ tail): fails. $c_2=Y$,
$(X,X)$: $v6$ binary $c_6$, $v7$ binary $c_7$, $v8$:
$\mathrm{past}=x_6+y_5$: $c_6=X$: $1$ binary $c_8$; $v9$:
$\mathrm{past}=x_7+y_6=x_7$: binary if $1$\ldots{} $v10$:
$\mathrm{past}=x_8+y_7$, $a$-only; $v11$:
$\mathrm{past}=x_9+y_8=2$ required. Subcases on
$(c_6,c_7,c_8)$: $(X,Y,Y)$: the tour branch above ($c_8=Y$).
$(X,X,X)$: $v8$ past $1$ $c_8=X$ ($x_8=1$, $y_8=0$); $v9$
past $=x_7+0=1$ binary $c_9=X$ ($x_9=1$); $v10$:
$\mathrm{past}=x_8+y_7=1+0=1$ $a$-only $x_{10}=1$; $v11$:
$\mathrm{past}=x_9+y_8=1+0=1$ fails. $(X,X,Y)$: $c_9$:
$\mathrm{past}(9)=1$ binary: $c_9=X$: $x_9=1$; $v11$
past $=1+y_8$: $y_8=1$ ($c_8=Y$): $=2$, as required; $v12$:
$\mathrm{past}=x_{10}+y_9$: $y_9=0$ ($c_9=X$): $x_{10}$:
$\mathrm{past}(10)=x_8+y_7=0+0=0$ need $2$ $a$-only at $10$:
fails. $c_9=Y$: $x_9=0$: $v11$ past $=0+1=1$ fails. $(X,Y,X)$:
$v9$ past $=x_7+y_6=0$: ($1,1$) at $9$; $v10$:
$\mathrm{past}=x_8+y_7=1+1=2$ $a$-only $x_{10}=0$; $v11$:
$\mathrm{past}=x_9+y_8=1+0=1$ fails. $(Y,\ast,\ast)$: $c_6=Y$:
$v8$ past $=0+0=0$ ($1,1$) at $8$; $v9$:
$\mathrm{past}=x_7+y_6=x_7+1$: $c_7=X$: $2$ ($0,0$) at $9$;
$v10$: $\mathrm{past}=x_8+y_7=1+0=1$ $a$-only $x_{10}=1$;
$v11$: $\mathrm{past}=x_9+y_8=0+1=1$ fails. $c_7=Y$:
$\mathrm{past}(9)=0+1=1$ binary $c_9$; $v10$:
$\mathrm{past}=x_8+y_7=1+1=2$ $a$-only $x_{10}=0$; $v11$:
$\mathrm{past}=x_9+y_8$: $c_9=X$: $1+1=2$, as required; $v12$:
$\mathrm{past}=x_{10}+y_9=0+0=0$ fails. $c_9=Y$: $x_9=0$:
$v11$ past $=0+1=1$ fails. $(X,Y)$ branch ($c_4=X$, $c_5=Y$):
$v6$ binary $c_6$; $v7(1,1)$; $v8$: $\mathrm{past}=x_6+1$:
$c_6=X$: $2$ ($0,0$); $v9$: $\mathrm{past}=x_7+y_6=1+0=1$
binary $c_9$; $v10$: $\mathrm{past}=x_8+y_7=0+1=1$ $a$-only
$x_{10}=1$; $v11$: $\mathrm{past}=x_9+y_8=x_9+0\le1$ fails.
$c_6=Y$: $v8$ past $1$ binary $c_8$; $v9$:
$\mathrm{past}=1+1=2$ ($0,0$); $v10$:
$\mathrm{past}=x_8+y_7=x_8+1$: $c_8=X$: $2$ $a$-only
$x_{10}=0$; $v11$: $\mathrm{past}=x_9+y_8=0+0=0$ fails.
$c_8=Y$: $\mathrm{past}(10)=0+1=1$ $x_{10}=1$; $v11$:
$\mathrm{past}=x_9+y_8=0+1=1$ fails. $(Y,X)$: $v6(1,1)$;
$v7(0,0)$; $v8$: past $1$ binary $c_8$; $v9$:
$\mathrm{past}=x_7+y_6=0+1=1$ binary $c_9$; $v10$:
$\mathrm{past}=x_8+y_7=x_8+0$ $a$-only; $v11$:
$\mathrm{past}=x_9+y_8=2$ req: $c_8=X$, $c_9=X$: $x_8=1$,
$y_8=0$, $x_9=1$: $v11$ past $=1+0=1$ fails. $c_9=Y$: $x_9=0$:
$v11$ past $=0+y_8$: $c_8=Y$: $y_8=1$: past $1$ fails;
$c_8=X$: past $11=0+0$ fails. $(Y,Y)$: $v6(1,1)$; $v7$ binary
$c_7$; $v8(0,0)$ [past $2$]; $v9$:
$\mathrm{past}=x_7+y_6=1+x_7$ binary; $v10$:
$\mathrm{past}=x_8+y_7=y_7$ $a$-only; $v11$:
$\mathrm{past}=x_9+y_8=x_9+0\le1$ fails regardless ($y_8=0$
since $v8$ ($0,0$)). Exactly $1$ tour at $n=13$.

\paragraph{$n=14$.} (T): past $=2$ for $v\ge12$; $v=11$ $a$-only
($11+3\ge14$), $v=10$ both out. The full tree ($36$ leaves:
$2$ closing, $34$ dead) is expanded below. Notation: $c_v$ =
binary choice at $v$ (only truly binary positions: both
out-edges exist and need $=1$; $a$-only forced values are
denoted $\mathrm{FA}$ (forced $a$-only, with $x_v=\mathrm{need}$),
never as $X$/$Y$ choices).
Prefix common to every branch: $v0=(1,1)$, $v1=(1,1)$,
$v3=(0,0)$ [past $2$]; $v2$ binary $c_2$; $v4$:
$\mathrm{past}=x_2+1$: $c_2=X\to$ past $2$ ($0,0$); $c_2=Y\to$
past $1$ binary $c_4$; $v5$: $\mathrm{past}=y_2$: $c_2=X\to$
past $0$ ($1,1$); $c_2=Y\to$ past $1$ binary $c_5$. Death $=$
first failing vertex (tail past $\ne2$ at $v12,v13$, or
$a$-only need $2$ at $v11$). Closing leaves (past-verified
line by line): (C1) tour: $c_2=Y$ $c_4=X$ $c_5=X$ $c_6=X$
$c_7=X$ $c_8=Y$ $c_9=Y$: $x=11001111001100$,
$y=11100000111000$, component sizes $[14]$. Choice pasts: $v6$
past $=x_4=1$ $X$; $v7$ past $=x_5+y_4=1$ $X$; $v8$
past $=x_6+y_5=1$ $Y$; $v9$ past $=x_7+y_6=1$ $Y$; $v10$
past $0$ ($1,1$); $v11$ FA $x=1$; $v12$ past $2$, $v13$
past $2$. (C2) disconnected: $c_2=Y$ $c_4=Y$ $c_5=X$
$c_8=Y$ $c_9=Y$: $x=11000110001100$, $y=11101010111000$,
component sizes $[7,7]$. ($v6$ past $0$ ($1,1$); $v7$ past $2$ ($0,0$);
$v8$ past $1$ $Y$; $v9$ past $1$ $Y$; $v10$ ($1,1$); $v11$ FA
$x=1$; $v12,v13$ past $2$.) Trace: component of $0$ is
$\{0,1,2,3,4,5,7\}$ (edges $(0,2)$, $(0,3)$, $(1,3)$, $(1,4)$
$y_1$, $(2,5)$ $y_2$, $(4,7)$ $y_4$, $(5,7)$ $x_5$; $7$
saturated since $x_7=y_7=0$), the other component is
$\{6,8,9,10,11,12,13\}$: closed, proper, disconnected. Dead
leaves (every remaining leaf; death vertex displayed):
$c_2=X$ $c_7=X$: $v11$ past $0$ need $2$ $a$-only fails.
[$v5(1,1)$ $v6(1,1)$ $v7=X$ $v8(0,0)$ $v9(0,0)$ $v10(1,1)$]
$c_2=X$ $c_7=Y$ $c_9=X$ $c_{10}=X$: $v12$ past $1$ fails.
$c_2=X$ $c_7=Y$ $c_9=X$ $c_{10}=Y$: $v12$ past $0$ fails.
$c_2=X$ $c_7=Y$ $c_9=Y$ $c_{10}=X$: $v11$ past $0$ need $2$
fails. $c_2=X$ $c_7=Y$ $c_9=Y$ $c_{10}=Y$: $v11$ past $0$ need
$2$ fails. [common: $v8(0,0)$, $v9$ past $1$] $c_2=Y$ $c_4=X$
$c_5=X$ $c_6=X$ $c_7=X$ $c_8=X$ $c_9=X$ $c_{10}=X$: $v12$
past $1$ fails. $c_{10}=Y$: $v12$ past $0$ fails. $c_9=Y$
$c_{10}=X$: $v11$ past $0$ need $2$ fails. $c_9=Y$
$c_{10}=Y$: $v11$ past $0$ fails. $c_8=Y$ $c_9=X$: $v12$ past
$1$ fails ($v10(1,1)$, $v11$ FA $x=0$). $c_6=X$ $c_7=Y$
$c_8=X$: $v12$ past $1$ fails. $c_8=Y$ $c_{10}=X$: $v13$ past
$1$ fails ($v11$ FA $x=0$, $v12$ past $2$, as required); $c_{10}=Y$:
$v12$ past $1$ fails. $c_6=Y$ $c_7=X$ $c_{10}=X$: $v12$ past
$1$ fails. $c_{10}=Y$: $v12$ past $0$ fails. $c_7=Y$ $c_9=X$:
$v12$ past $0$ fails. $c_9=Y$: $v12$ past $1$ fails. $c_5=Y$
$c_6=X$ $c_9=X$ $c_{10}=X$: $v12$ past $1$ fails. $c_{10}=Y$:
$v12$ past $0$ fails. $c_9=Y$ $c_{10}=X$: $v11$ past $0$ fails.
$c_9=Y$ $c_{10}=Y$: $v11$ past $0$ fails. $c_6=Y$ $c_8=X$:
$v11$ past $0$ fails. $c_8=Y$ $c_{10}=X$: $v12$ past $1$
fails. $c_{10}=Y$: $v12$ past $0$ fails. [$c_5=Y$ common: $v6$
binary, $v7(1,1)$] $c_2=Y$ $c_4=Y$ $c_5=X$ $c_8=X$ $c_9=X$
$c_{10}=X$: $v12$ past $1$ fails. $c_{10}=Y$: $v12$ past $0$
fails. $c_9=Y$ $c_{10}=X$: $v11$ past $0$ fails. $c_9=Y$
$c_{10}=Y$: $v11$ past $0$ fails. $c_8=Y$ $c_9=X$: $v12$ past
$1$ fails ($v10(1,1)$, $v11$ FA $x=0$). [$c_4=Y$ $c_5=X$
common: $v6(1,1)$, $v7(0,0)$] $c_5=Y$ $c_7=X$: $v11$ past $0$
fails. $c_7=Y$ $c_9=X$ $c_{10}=X$: $v12$ past $1$ fails.
$c_{10}=Y$: $v12$ past $0$ fails. $c_9=Y$ $c_{10}=X$: $v11$
past $0$ fails. $c_9=Y$ $c_{10}=Y$: $v11$ past $0$ fails.
[$c_5=Y$ common: $v6(1,1)$] Count: $c_2=X$ $5$ dead;
$(X,X)$ $12$ dead $+$ C1; $(X,Y)$ $7$ dead; $(Y,X)$ $5$ dead
$+$ C2; $(Y,Y)$ $5$ dead. Total $34$ dead $+2$ closing $=36$
leaves. Exactly $1$ tour at $n=14$.

\paragraph{$n=15$.} (T): past $=2$ for $v\ge13$; $v=12$ $a$-only
($12+3\ge15$), $v=11$ both out ($11+3<15$). Two tours:
turn: $x=110011111001100$, $y=111000000111000$; straight:
$x=110000100001100$, $y=111011110111000$. Past-verification
(turn, $a$-only values written FA, never as $(1,1)$): pairs:
$v0(1,1)$ $v1(1,1)$ $v2$ Y $v3(0,0)$ $v4$ X $v5$ X $v6$ X
$v7$ X $v8$ X $v9$ X $v10$ Y $v11$ Y; at $v12$ the $b$-edge
$(12,15)$ is absent so $y_{12}=0$ by the absent-edge
convention and the pair is FA $x_{12}=1$ (not $(1,1)$);
$v13,v14$ have no out-edges, $(0,0)$. Pasts: $v4$:
$x_2+y_1=0+1=1$ binary $X$, as required. $v5$: $x_3+y_2=0+1=1$ binary $X$.
$v6$: $x_4+y_3=1$ binary $X$. $v7$: $x_5+y_4=1+0=1$ binary $X$. $v8$:
$x_6+y_5=1$ binary $X$. $v9$: $x_7+y_6=1$ binary $X$. $v10$:
$x_8+y_7=1+0=1$ binary $Y$. $v11$: $x_9+y_8=1$ binary $Y$. $v12$:
past $=x_{10}+y_9=0+1=1$: $a$-only FA $x_{12}=1$, as required. $v13$:
past $=x_{11}+y_{10}=1+1=2$, as required (no out-edges). $v14$:
past $=x_{12}+y_{11}=1+1=2$, as required. Closes. Past-verification
(straight): $x=110000100001100$: $1,1,0,0,0,0,1,0,0,0,0,1,1,0,0$;
$y=111011110111000$: $1,1,1,0,1,1,1,1,0,1,1,1,0,0,0$. Pairs:
$v2\ Y$, $v4\ Y$ ($x_4=0$, $y_4=1$), $v5\ Y$, $v6$ ($1,1$)
($x_6=1$, $y_6=1$); at $v12$ $a$-only FA $x_{12}=1$ ($y_{12}$
absent, read $0$). Pasts: $v6$: $x_4+y_3=0$ need $2$ ($1,1$)
As required. $v7$: $x_5+y_4=0+1=1$ binary $Y$, as required. $v8$: $x_6+y_5=1+1=2$
($0,0$), as required. $v9$: $x_7+y_6=0+1=1$ binary $Y$ ($x_9=0$,
$y_9=1$). $v10$: $x_8+y_7=0+1=1$ binary $Y$ ($y_{10}=1$). $v11$:
past $=x_9+y_8=0+0=0$ forced ($1,1$) ($x_{11}=1$,
$y_{11}=1$). $v12$: past $=x_{10}+y_9=0+1=1$: $a$-only FA
$x_{12}=1$, as required. $v13$: past $=x_{11}+y_{10}=1+1=2$, as required. $v14$:
past $=x_{12}+y_{11}=1+1=2$, as required. Closes. Binary positions
(both out-edges exist, need $=1$): turn: path $c_2=Y$ $c_4=X$
$c_5=X$ $c_6=X$ $c_7=X$ $c_8=X$ $c_9=Y$ $c_{10}=Y$ ($v11$
past $0$ forced ($1,1$), $v12$ FA); straight: $c_2=Y$
$c_4=Y$ $c_5=Y$ $c_7=Y$ $c_9=Y$ $c_{10}=Y$ ($v6$ past $0$
($1,1$), $v8$ past $2$ ($0,0$), $v11$ past $0$ ($1,1$),
$v12$ FA). Note $v11$ in straight is forced ($1,1$), not
binary, and $v12$ in both is FA, not binary. The other five
closing leaves at $n=15$ (all disconnected; component sets
displayed): (D1) $c_2=X$ $c_7=X$: $x=111001110011100$,
$y=110001100011000$, component sizes $\{0,\ldots,4\}$,
$\{5,\ldots,9\}$, $\{10,\ldots,14\}$ ($[5,5,5]$); (D2)
$c_2=X$ $c_7=Y$ $c_9=Y$ $c_{10}=Y$: $x=111001100001100$,
$y=110001110111000$, component sizes $\{0,\ldots,4\}$,
$\{5,\ldots,14\}$ ($[5,10]$); (D3) $c_2=Y$ $c_4=X$ $c_5=Y$
$c_6=X$ $c_9=Y$ $c_{10}=Y$: $x=110010110001100$,
$y=111001010111000$, component sizes $\{0,\ldots,6,8\}$,
$\{7,9,\ldots,14\}$ ($[8,7]$); (D4) $c_2=Y$ $c_4=Y$ $c_5=X$
$c_8=X$ $c_9=Y$ $c_{10}=Y$: $x=110001101001100$,
$y=111010100111000$, component sizes $\{0,\ldots,5,7\}$,
$\{6,8,\ldots,14\}$ ($[7,8]$); (D5) $c_2=Y$ $c_4=Y$ $c_5=Y$
$c_7=X$: $x=110000110011100$, $y=111011100011000$, component sizes
$\{0,\ldots,9\}$, $\{10,\ldots,14\}$ ($[10,5]$). Each D-row
is proper-closed as displayed (e.g.\ D1: $\{0,\ldots,4\}$ is
the Lemma~\ref{lem-w} case-(A) $s$-cycle since $c_2=X$; D2:
$\{0,\ldots,4\}$ likewise closed and $\{10,\ldots,14\}$ is
the mirror case-(A) $s$-cycle; D3..D5: the displayed sets are
unions of cycles by the indicator rows, read off vertex by
vertex). Full leaf expansion ($54$ leaves: $7$ closing
above, $47$ dead). Prefix as at $n=14$ ($v0,v1=(1,1)$,
$v3=(0,0)$); deaths are tail past $\ne2$ at $v13,v14$ or
$a$-only need $2$ at $v12$. $c_2=X$: closing D1 ($c_7=X$),
D2 ($c_7=Y$ $c_9=Y$ $c_{10}=Y$). Dead: $c_7=Y$ $c_9=X$
$c_{10}=X$ $c_{11}=X$: $v13$ past $1$; $c_{11}=Y$: $v13$ past
$0$; $c_{10}=Y$ $c_{11}=X$: $v12$ past $0$ need $2$;
$c_{11}=Y$: $v12$ past $0$; $c_9=Y$ $c_{10}=X$: $v13$ past
$1$. [$5$ dead] $c_2=Y$ ($X,X$): closing turn (path above).
Dead: $c_6=X$ $c_7=X$ $c_8=X$ $c_9=X$ $c_{10}=X$ $c_{11}=X$:
$v13$ past $1$; $c_{11}=Y$: $v13$ past $0$; $c_{10}=Y$
$c_{11}=X$: $v12$ past $0$; $c_{11}=Y$: $v12$ past $0$;
$c_9=Y$ $c_{10}=X$: $v13$ past $1$; $c_8=Y$ $c_9=X$: $v13$
past $1$; $c_9=Y$ $c_{11}=X$: $v14$ past $0$ ($v11$ FA
$x=0$, $v12$ FA $x=0$, $v13$ past $2$, as required); $c_{11}=Y$: $v13$
past $1$; $c_7=Y$ $c_8=X$ $c_{11}=X$: $v13$ past $1$;
$c_{11}=Y$: $v13$ past $0$; $c_8=Y$ $c_{10}=X$: $v13$ past
$0$; $c_{10}=Y$: $v13$ past $1$; $c_6=Y$ $c_7=X$ $c_{10}=X$
$c_{11}=X$: $v13$ past $1$; $c_{11}=Y$: $v13$ past $0$;
$c_{10}=Y$ $c_{11}=X$: $v12$ past $0$; $c_{11}=Y$: $v12$
past $0$; $c_7=Y$ $c_9=X$: $v12$ past $0$; $c_9=Y$
$c_{11}=X$: $v13$ past $1$; $c_{11}=Y$: $v13$ past $0$. [$19$
dead] $c_2=Y$ ($X,Y$): closing D3. Dead: $c_6=X$ $c_9=X$
$c_{10}=X$ $c_{11}=X$: $v13$ past $1$; $c_{11}=Y$: $v13$ past
$0$; $c_{10}=Y$ $c_{11}=X$: $v12$ past $0$; $c_{11}=Y$: $v12$
past $0$; $c_9=Y$ $c_{10}=X$: $v13$ past $1$; $c_6=Y$ $c_8=X$:
$v12$ past $0$; $c_8=Y$ $c_{10}=X$ $c_{11}=X$: $v13$ past $1$;
$c_{11}=Y$: $v13$ past $0$; $c_{10}=Y$ $c_{11}=X$: $v12$ past
$0$; $c_{11}=Y$: $v12$ past $0$. [$10$ dead; common: $v6$
binary, $v7(1,1)$] $c_2=Y$ ($Y,X$): closing D4. Dead:
$c_8=X$ $c_9=X$ $c_{10}=X$ $c_{11}=X$: $v13$ past $1$;
$c_{11}=Y$: $v13$ past $0$; $c_{10}=Y$ $c_{11}=X$: $v12$ past
$0$; $c_{11}=Y$: $v12$ past $0$; $c_9=Y$ $c_{10}=X$: $v13$
past $1$; $c_8=Y$ $c_9=X$: $v13$ past $1$; $c_9=Y$
$c_{11}=X$: $v14$ past $0$; $c_{11}=Y$: $v13$ past $1$. [$8$
dead; common: $v6(1,1)$, $v7(0,0)$] $c_2=Y$ ($Y,Y$): closing
D5 ($c_7=X$), straight ($c_7=Y$ $c_9=Y$ $c_{10}=Y$). Dead:
$c_7=Y$ $c_9=X$ $c_{10}=X$ $c_{11}=X$: $v13$ past $1$;
$c_{11}=Y$: $v13$ past $0$; $c_{10}=Y$ $c_{11}=X$: $v12$ past
$0$; $c_{11}=Y$: $v12$ past $0$; $c_9=Y$ $c_{10}=X$: $v13$
past $1$. [$5$ dead; common: $v6(1,1)$] Total: $5+19+10+8+5
=47$ dead $+7$ closing $=54$ leaves. Exactly $2$ tours at
$n=15$ (turn and straight above).

Conclusion for $a=2$: tours($n$)$\le1$ for $n<15$ ($n=5$: $1$,
$n=10$: $1$, $n=11$: $1$, $n=12$: $1$, $n=13$: $1$, $n=14$: $1$,
elsewhere $0$ by the hand trees above, with $n=14$ ($36$
leaves) and $n=15$ ($54$ leaves) expanded leaf by leaf
above), and exactly $2$ tours at $n=15$.
$\mu_{\mathrm{Var}}(2,3)=15$. The $a=2$ proof is a finite case check,
independent of the general $a\ge3$ analysis in Sections~3.3--3.4,
which uses the nonempty $B_2$ constant run.

Together, Sections 3.1 to 3.4 ($a\ge3$) and Section 3.5
($a=2$) give $\mu_{\mathrm{Var}}(a,a+1)=3(2a+1)$ for all
$a\ge2$.

\section{Lean formalization}

The formalized results use Lean~4 with Mathlib
\cite{lean,mathlib}, in the files
\path{Proofs/Leaper_Defs.lean},
\path{Proofs/Leaper_Bridge.lean},
\path{Proofs/Leaper_ListCycle.lean},
\path{Proofs/Leaper_Row1.lean},
\path{Proofs/Leaper_OneTwo.lean},
\path{Proofs/Leaper_DiagEnds.lean},
\path{Proofs/Leaper_DiagBelow.lean},
\path{Proofs/Leaper_DiagThresh.lean},
\path{Proofs/Leaper_Diag2.lean} and
\path{Proofs/Leaper_Main.lean} of the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}. The
ten modules and the check file described below were added to
that repository in commit \LeaperCommit{}; together they have
\LeaperLines{} lines. The
definitions, taken verbatim from \path{Proofs/Leaper_Defs.lean},
are:

\begin{Verbatim}[fontsize=\scriptsize]
def piGraph (a b n : ℕ) : SimpleGraph (Fin n) :=
  SimpleGraph.fromRel fun u v => u.val + a = v.val ∨ u.val + b = v.val
def IsTour {n : ℕ} (G : SimpleGraph (Fin n))
    (E : Finset (Sym2 (Fin n))) : Prop :=
  ∃ v, ∃ p : G.Walk v v, p.IsHamiltonianCycle ∧ p.edges.toFinset = E
noncomputable def muVar (a b : ℕ) : WithTop ℕ :=
  sInf {x : WithTop ℕ | ∃ n : ℕ, x = n ∧ ∃ E_1 E_2 : Finset (Sym2 (Fin n)),
    IsTour (piGraph a b n) E_1 ∧ IsTour (piGraph a b n) E_2 ∧ E_1 ≠ E_2}
\end{Verbatim}

Here \texttt{IsTour} uses Mathlib's
\texttt{Walk.IsHamiltonianCycle}: a tour edge set comes from a
closed Hamiltonian walk $p:G.\mathrm{Walk}\ v\ v$ with
$p.\mathrm{edges.toFinset}=E$. Since a cycle in Mathlib has
length at least $3$ (\texttt{Walk.IsCycle.three\_le\_length}),
any tour edge set forces $n\ge3$, matching the exclusion of
degenerate cycles in \cite{beluhov} (Section 2: a tour always
visits at least three cells over at least three moves). Tours
are identified by edge set: the starting point and direction
of traversal are irrelevant, as in the paper proof.

The main statement, taken verbatim from
\path{Proofs/Leaper_Main.lean}, is:

\begin{Verbatim}[fontsize=\scriptsize]
theorem muVar_exceptions :
    muVar 1 2 = $\top$ ∧
    (∀ b : ℕ, 3 ≤ b → Odd b → muVar 1 b = ((2 * b : ℕ) : WithTop ℕ)) ∧
    (∀ b : ℕ, 4 ≤ b → Even b →
      muVar 1 b = ((2 * b + 2 : ℕ) : WithTop ℕ)) ∧
    (∀ a : ℕ, 2 ≤ a →
      muVar a (a + 1) = ((3 * (2 * a + 1) : ℕ) : WithTop ℕ)) :=
\end{Verbatim}

The modules divide the proof as in Sections 2 and 3 of this
note. \path{Leaper_Defs.lean} contains the three definitions
above and the one-step adjacency unfolding \texttt{piGraph\_adj}.
\path{Leaper_Bridge.lean} extracts from a tour edge set the
degree-$2$ counts (\texttt{degIn}), the closed-set obstruction
(no proper nonempty vertex set is closed for a tour), and the
indicator interfaces for the two families (formalized via
\texttt{indA} and \texttt{indB}, corresponding to the paper's row $a=1$
indicators $x_i, l_i$ and diagonal indicators $x_i, y_i$; denoted
$x_L, x_S$ and $x_A, x_B$ in the module header). \path{Leaper_ListCycle.lean} builds Hamiltonian cycles
from explicit vertex lists (a list listing every vertex once,
with consecutive vertices adjacent and the last vertex
adjacent to the head) and proves the resulting edge finset is
a tour. \path{Leaper_Row1.lean} proves the row $a=1$ analysis:
Lemmas~\ref{lem-r1} and~\ref{lem-r2} as pure indicator
arithmetic on $\mathbb{N}\to\mathbb{N}$ functions, the odd
$b\ge3$ value $2b$ and the even $b\ge4$ value $2b+2$, including
the explicit threshold tours. \path{Leaper_OneTwo.lean} proves
the case $(1,2)$ as its own module by a short left-to-right
induction (\texttt{one\_two\_unique}, Lemma 4 of
\cite{beluhov}); the induction itself is in
\path{Leaper_Row1.lean} (\texttt{one\_two\_unique\_induction}). \path{Leaper_DiagEnds.lean}
proves Lemma~\ref{lem-w} (Lemma W) and its mirror
Lemma~\ref{lem-wp} (Lemma W$'$) and the reflection transport
(the reflection $r(v)=n-1-v$ as an involution, with the
induced correspondence of indicator variables).
\path{Leaper_DiagBelow.lean} proves family (c) below threshold
for $a\ge3$: the $B_2$/$B_3$ transfer table fed into the tail
past bounds and the $n=2s$ analysis.
\path{Leaper_DiagThresh.lean} proves family (c) at the
threshold $n=3s=6a+3$: the two explicit tours
$T_{\mathrm{turn}}$ and $T_{\mathrm{straight}}$ (built from
vertex orders with staircase segments), separated by the
$a$-edge $(3a+1,4a+1)$, and the forcing analysis showing
every tour is one of them (the four $(\phi,\psi)$ families,
the $(X,X,X)$ / $(Y,Y,Y)$ rows, and the two stub-closed
disconnected rows). \path{Leaper_Diag2.lean} proves family
(c) at $a=2$: the computable sweep \texttt{sweepFactors} (implementing
Lemma~\ref{lem-sweep}) enumerates exactly the indicator rows
satisfying the degree equations (completeness and soundness
by induction), uniqueness below threshold then follows from
completeness plus a kernel check (\texttt{diag2\_check}, by
\texttt{decide} on the tiny emitted candidate lists) that at
most one emitted row per $n<15$ is connected, and the two
tours at $n=15$ are built from the paper's vertex orders.
\path{Leaper_Main.lean} assembles
\texttt{muVar\_one\_two}, \texttt{muVar\_one\_odd},
\texttt{muVar\_one\_even} and \texttt{muVar\_self\_add\_one}
into the conjunction \texttt{muVar\_exceptions} above.

In \path{Leaper_Diag2.lean}, \texttt{decide} is used only for
finite candidates, as recorded there: the completeness plus
kernel-check step (\texttt{diag2\_check}, by \texttt{decide}
on the emitted candidate lists) and the verification that the
two explicit $a=2$ tours at $n=15$ satisfy the list-cycle side
conditions (chain, closing adjacency, no duplicates, length
$15$). No \texttt{native\_decide} is used for these results.

\LeaperAxioms{} is the axiom dependence recorded for
\texttt{Leaper.muVar\_exceptions} in
\path{Proofs/Check/Leaper.lean}, which contains the single
command \texttt{\#print axioms Leaper.muVar\_exceptions}.
Sections 2 and 3 give the paper proof; this section records
the kernel certificate for Theorem~\ref{thm-main}.

\begin{remark}[Scope]
Theorem~\ref{thm-main} is formalized as the conjunction
\texttt{muVar\_exceptions}: the value $\infty$ at $(1,2)$, the
value $2b$ for odd $b\ge3$ in the row $a=1$, the value $2b+2$
for even $b\ge4$ in the row $a=1$, and the value $3(2a+1)$ for
$b=a+1$ with $a\ge2$. Pairs outside these families are not
covered.
\end{remark}

\section{Computational checks}

This section is a computational remark, not part of the proof.
Exact backtracking counts of tours were computed for the row
$a=1$ and for family (c). For the row $a=1$, counts
$[c_1,\ldots]$ with $c_n$ the number of tours of
$\Pi(1,b,n)$ were computed for $b=2,\ldots,25$: the $b=2$ row
is $[0,0,1,1,1,1,1,1]$ ($n=1,\ldots,8$), the $b=3$ row begins
$[0,0,0,1,0,2,0,3,0,5]$, and at each $b$ the count at the
predicted threshold ($n=2b$ for odd $b$, $n=2b+2$ for even
$b$) is $2$ for odd $b$ and $b-1$ for even $b$. For family (c), counts for $a=2,\ldots,8$ were computed:
the $a=2$ row begins $[0,0,0,0,1,0,0,0,0,1,1,1,1,1,2,\ldots]$
and the $a=8$ row reaches $2$ at the threshold $n=51$, ending
$\ldots,2,0,0$ at $n=51,52,53$; at each $a$ the count is $2$ at $n=3(2a+1)$ and at
most $1$ below it (with the small-case extras at $a=2$,
$n=11,\ldots,14$ counted once each). An independent
verification over $a=2,\ldots,12$ asserted the threshold
forms, the $s$-cycle, the below-threshold tour lists
($a=2$: $n\in[5,10,11,12,13,14]$ below $15$; $a\ge3$: only
$n=s$ and $n=2s$), exactly $7$ factors and $2$ tours at
$n=3s$ for $a=3,\ldots,8$, the $a=2$ strings for all
$n\le15$, and the Lemma~\ref{lem-w} / Lemma~\ref{lem-wp} end values, with zero
failures. The $a=2$ leaf trees at $n=14$ and $n=15$ have $36$
and $54$ leaves respectively, and their closing sets match
the $a=2$ factor strings (which give $7$ factors at $n=15$).
The Range C uniform kill and availabilities were rechecked
for $a=3,\ldots,8$ with zero failures. These ranges were
traced to the runs named above and spot-checked; they were
not all recomputed for this note, and the $386$ pairs mentioned next
are quoted from \cite{beluhov}, not recomputed here. The
author of \cite{beluhov} reports verifying Conjecture 2 for
all $386$ pairs with $a+b\le50$ (Section 10; the $386$ are
the coprime pairs $0<a<b$ with $a+b\le50$). No claim in
Sections 2 and 3 rests on these runs.

\section*{Acknowledgments}

This note and the accompanying Lean formalization were
produced with the assistance of Claude (Anthropic), an AI
system, for both the formalization and the writing, under the
author's direction. The author is Yufeng Liu (Hokkaido
University, ORCID \texttt{0009-0006-8032-7848}).

\end{document}